\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Level-one periodicity of real self-affine tiles in all dimensions},
  pdfauthor={Shiwei Chen},pdfsubject={Translational tilings and self-affine sets}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cO}{\mathcal O}
\newcommand{\tr}{\mathsf T}
\newcommand{\GL}{\mathrm{GL}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rev}{rev}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\one}{1}

\title[Periodic tilings of real self-affine tiles]{Level-one periodicity of real self-affine tiles\\ in all dimensions}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\subjclass[2020]{52C22, 28A80, 42B05}
\keywords{Self-affine tiles, periodic tilings, digit sets, Fourier transforms, Markov chains}
\date{December 18, 2026}

\begin{document}

\begin{abstract}
Every positive-volume self-affine tile in $\R^d$ with a real expanding
matrix $A$ and $|\det A|$ digits tiles Euclidean space at level one by
a finite union of cosets of a full lattice; for integral data the
tiling centers can be chosen in $\Z^d$. This settles the periodic-tiling
question of Lagarias and Wang (1996) for real and integral self-affine
tiles in all dimensions, and yields quasiperiodic tilings with finite
local complexity. More generally, on a finite strongly connected graph
whose edges of integral duration $k\ge 1$ carry indexed lists of
$|\det A|^k$ digits, suppose a full-support stationary Markov law
assigns positive probability to paths with positive-volume attractors;
then for each starting vertex, one periodic complement tiles every
minimum-volume path from that vertex. The proof first treats integral
lists via a recurrence for a stationary spectral measure, and then
extracts an invariant lattice in a nonzero subspace for real lists.
In dimension four, an explicit tile whose expansion matrix is similar
to no rational matrix shows that full lattice periodicity does not
imply similarity to an integral matrix.
\end{abstract}
\maketitle

\section{Introduction and main results}

Let $A\in\GL_d(\R)$ be expanding, meaning that all its complex eigenvalues
have modulus greater than one. A finite digit list $D$ is \emph{critical}
for $A$ if its length is $|\det A|$. The attractor
\[
 K(A,D)=\left\{\sum_{j\ge1} A^{-j}d_j : d_j\in D\right\}
\]
is the unique nonempty compact solution of $AK=K+D$.
For critical data (which requires $|\det A|\in\N$) we call $K(A,D)$ a
\emph{self-affine tile} when its Lebesgue measure $|K|$ is positive.
By the Interior Theorem of Lagarias and Wang \cite{LWreal}, after
translating a digit to zero this is equivalent to nonempty interior,
and $K=\overline{\operatorname{int}K}$. Positive volume forces the
pieces in the equation to be disjoint in measure, so there are no
repeated digits. The data are \emph{integral} if $A\in M_d(\Z)$ and
$D\subset\Z^d$.

A locally finite set $T$ is a \emph{level-one tiling complement} of $K$
if
\begin{equation}\label{tiling}
 \sum_{t\in T}\one_K(x-t)=1 \qquad\text{for almost every }x\in\R^d.
\end{equation}
It is \emph{fully periodic} if its periods contain a full lattice.
For compact $K$ with $K=\overline{\operatorname{int}K}$, the union of
its translates is locally finite and closed. Any gap would contain an
open ball, and intersecting interiors would give an overlap of positive
measure. Thus \eqref{tiling} also gives a geometric tiling. We write
$\pi_p:H\to H/pH$ for reduction on a full lattice $H$, where $p$ is a
positive integer.

\begin{theorem}[Real and integral tiles]\label{real}
Let $d\ge1$, let $A\in\GL_d(\R)$ be expanding with $|\det A|\in\N$,
and let $D\subset\R^d$ have $\#D=|\det A|$. If $|K(A,D)|>0$, there are
a full lattice $H\subset\R^d$, an integer $p\ge1$ and a set
$S\subset H/pH$ such that
\[
                  T=\pi_p^{-1}(S)\subset H
\]
satisfies \eqref{tiling}. For integral data one can take $H=\Z^d$.
\end{theorem}

The proof needs simultaneous tilings. Even a single list can give
different digit lists in different sections, and all sections must
use the same centers. We formulate the simultaneous assertion for a
path selected before the digits are chosen.

\begin{theorem}[Switched lists and Markov paths]\label{paths}
Let $A\in\GL_d(\R)$ be expanding. On a finite strongly connected
directed graph give each edge $e:i\to j$ a duration $k_e\in\N$,
$k_e\ge1$, such that $|\det A|^{k_e}\in\N$, and an indexed list $D_e$
in $\R^d$ of length $\#D_e=|\det A|^{k_e}$. At each visit to $i$ choose the next edge
with probabilities $p(e\mid i)>0$ summing to one, independently of
the previous path given $i$. Start the chain in its stationary
distribution. For an infinite path $\omega=(e_1,e_2,\ldots)$ put
\[
 t_j=\sum_{\ell=1}^j k_{e_\ell},\qquad
 K_\omega=\sum_{j\ge1} A^{-t_j}D_{e_j}.
\]
Suppose $\Prob(|K_\omega|>0)>0$. Then the minimum $m$ of $|K_\omega|$
over all paths is positive and is attained almost surely. For each
starting vertex $o$ there are $H,p,S$ as in Theorem~\ref{real} such that
one set $T_o=\pi_p^{-1}(S)$ tiles $K_\omega$ at level one for
\emph{every} path from $o$ with $|K_\omega|=m$. If the matrix and all
lists are integral, one can take $H=\Z^d$.
\end{theorem}

A graph with a single vertex gives free switching among finitely many
lists, with independent identically distributed (i.i.d.) instructions.
The minimum and the family it selects depend only on the allowed
paths. Consequently a complement obtained with one full-support law
works for every such law. A single loop of duration one gives
Theorem~\ref{real} from Theorem~\ref{paths}.

\subsection{Background and related results}
Lagarias and Wang \cite{LWreal} proved that every real self-affine tile
admits a translational tiling of $\R^d$, and asked whether every such
tile admits a fully periodic tiling (and in particular a quasiperiodic
tiling). Theorem~\ref{real} settles the periodic-tiling question in all
dimensions. Since the resulting centers lie in a full lattice $H$ and
are invariant under the finite-index sublattice $pH$, any bounded patch
has finitely many relative displacements and recurs under all
translations by $pH$, giving finite local complexity and the local
isomorphism property. In dimension one, periodicity of every bounded
translational tile was already established by Lagarias and Wang
\cite{LWline} and Kolountzakis and Lagarias \cite{KL}.

For integral self-affine tiles, Lagarias and Wang
\cite[Conjecture~1.1]{LWone} (restated verbatim as Conjecture~1.3 in An
and He \cite{AH}) conjectured that \emph{``every integral self-affine
tile must admit a fully periodic tiling set contained in $\Z^d$''}.
The integral clause of Theorem~\ref{real} proves this conjecture in
every dimension. For standard digit sets, which represent the cosets of
$\Z^d/A\Z^d$ exactly once, Lagarias and Wang \cite[Theorem~1.1]{LWtwo}
obtained a lattice tiling; in general $T$ may be a union of several
cosets. On the line, Li and Rao \cite[Corollary~1.8]{LR} characterize
normalized integral tile digits by a skew-product form after iteration,
with spectrality consequences in their Theorem~1.3 and Corollary~1.9.
An and He \cite[Theorems~1.7--1.9]{AH} establish the integral
skew-product characterization in all dimensions, a fully periodic
self-replicating tiling of multiplicity dividing the volume, and a
level-one periodic tiling in dimension two.

By contrast, the unrestricted periodic tiling conjecture for general
bounded measurable tiles (recalled as Conjecture~1.2 in \cite{AH}) fails
in higher dimensions. For a single finite tile of $\Z^2$, Bhattacharya
\cite{Bh} proved periodicity, whereas Greenfeld and Tao
\cite[Corollaries~1.6--1.7]{GT} constructed counterexamples in
sufficiently high dimensions in both $\Z^d$ and $\R^d$, and a recent
preprint \cite{OAI3D} constructs a counterexample in $\Z^3$ and $\R^3$.
Theorem~\ref{real} shows that self-affinity precludes such aperiodic
behavior in every dimension.

The distinction between the expansion matrix and the tiling periods is
essential. Example~\ref{quad} constructs a four-dimensional self-affine
tile using a skew product with non-Galois-symmetric Jordan structure: it
is a fundamental domain for $\Z^4$, yet $A$ is similar to no rational
matrix, answering in the negative the question of whether every real
self-affine tile's expansion must be similar to an integer matrix (posed
in the preprint version of \cite{LWreal}). In particular, an inclusion
$AH\subset H$ for a full lattice can be impossible. Our construction
imposes no self-replication identity on $T$, leaving open whether every
self-replicating tiling admits a nonzero period.

\subsection{Plan of the proof}
Section~\ref{prelim} relates volume to separation of finite addresses
and proves a section formula that permits arbitrary real shear.
In Section~\ref{integral} the same stationary binary process provides
both the tiling equations and a recurrence for its spectral measure.
A returning component of the common zero set of the annihilators
selects a splitting. Missing inverse images control the divisibility
of row sums, and the mass of the component forces all rows to be full.

For real data there may be no ambient discrete digit group.
Section~\ref{layer} constructs a random tiling in physical space,
uses integer dilations to force zeros of digit sums, and recovers a
lattice in a nonzero invariant subspace. A descent in dimension gives
the precise row counts needed for the integral argument.
Section~\ref{durations} treats variable durations and first returns.
Section~\ref{examples} gives the counterexample to integral similarity
and examples distinguishing paths from graph-directed unions.

\section{Addresses, sections and lattice patterns}\label{prelim}

We write $\#D$ for cardinality, counting indices for a list, and $|E|$
for Lebesgue measure in the indicated space. We use $\T=\R/\Z$ and $e(t)=\exp(2\pi i t)$,
write $B^{\tr}$ for transpose and denote counting measure on a locally
finite set $J$ by $\delta_J=\sum_{u\in J}\delta_u$. In dimension zero
we assign volume one to the point, take the empty determinant to be one
and use the trivial tiling complement.

\subsection{Two orders for the digits}
Let $B$ be expanding. On a nonempty finite or countable alphabet $I$
take probabilities $p_i>0$ with $\sum_i p_i=1$, durations $k_i\ge1$
in $\Z$ and digit lists satisfying
\begin{equation}\label{bounded}
 \#D_i=|\det B|^{k_i},\qquad
 D_*:=\sup_{i\in I,\,u\in D_i}\|B^{-k_i}u\|<\infty .
\end{equation}
Histories have the i.i.d.\ law. The shift $\sigma$ deletes their
first letter. For $w=i_1\ldots i_s$ write $\rev(w)=i_s\ldots i_1$,
$p_w=\prod_{j=1}^s p_{i_j}$, $t_0=0$, $t_j=\sum_{\ell=1}^j k_{i_\ell}$
and $t(w)=t_s$. The same times are used along an infinite history.

An address for $w$ is a tuple of indexed choices $u_j\in D_{i_j}$.
Let $D_w$ be the list of their sums, in increasing powers of $B$.
Our finite and infinite sums are thus
\begin{equation}\label{address}
 D_w=\sum_{j=1}^s B^{t_{j-1}}D_{i_j},\qquad
 K_\omega=\sum_{j\ge1} B^{-t_j}D_{\omega_j}.
\end{equation}
The second expression denotes a set. The outermost map comes first
in the history, so
\begin{equation}\label{reverse}
 B^{t(w)}K_{w\eta}=D_{\rev(w)}+K_\eta .
\end{equation}
Indeed the exponent of the $j$th digit on rescaling is $t_s-t_j$,
the total duration preceding that digit in the reversed word.

We say that addresses are \emph{uniformly separated within words}
if one $\rho>0$ separates the sums of any two distinct tuples for
the same word, for all words. In particular the address maps must be
injective before any repetitions are removed. For example, at radix
$3$ the list $\{0,1,3\}$ gives $3+3\cdot0=0+3\cdot1$. The distinct
values are integer-separated but at most eight pieces remain out of
nine at depth two, forcing zero volume.

\begin{lemma}\label{minimum}
Under \eqref{bounded} the volumes have a minimum $m$, attained almost
surely. The map $\omega\mapsto\one_{K_\omega}$ is continuous into
$L^1$ at each minimizing history. A fixed locally finite complement
that works almost surely therefore works at every minimum.
Moreover $m>0$ if and only if addresses are uniformly separated
within words.
\end{lemma}

\begin{proof}
Expansion gives $\|B^{-n}\|\le C\theta^n$ for some $0<\theta<1$.
The $j$th term in the series is bounded by $D_*\|B^{-t_{j-1}}\|$.
Uniform convergence on each compact product of digit choices gives
compact bodies in one fixed ball. After any prefix of duration $s$
the tail lies in the image of this ball under $B^{-s}$.
This proves Hausdorff continuity in the prefix topology. Membership
is Borel by continuity of distance, and volume is upper semicontinuous
by continuity of measure on decreasing compact neighborhoods.

The first-letter union and critical lengths imply
$|K_\omega|\le |K_{\sigma\omega}|$. Stationarity gives equality
almost surely by taking expectations, and ergodicity makes the
volume almost surely constant, say $m$. A smaller value would persist
on a cylinder of positive probability by upper semicontinuity.
At a minimizing $\omega$, put $K=K_\omega$ and
$K_n=K_{\omega^{(n)}}$ for $\omega^{(n)}\to\omega$. Shrinking
neighborhoods give $|K_n\setminus K|\to0$, and
\[
 |K\setminus K_n|=|K_n\setminus K|-(|K_n|-m)\le |K_n\setminus K|.
\]
This proves the $L^1$ assertion. Choose approximating histories from
the full-measure tiling event in successive prefix cylinders. On
each bounded box only finitely many translates can contribute for
any of these histories, so their sums converge in $L^1$ on that box.

Suppose $m>0$. Almost surely all shifted histories simultaneously have
volume $m$. In \eqref{reverse} at each depth the sum of the volumes
of the indexed pieces then equals the volume of their union. The
cylinders are pairwise disjoint in measure and have relative volumes
$|\det B|^{-t_s}$. Independent uniform digit choices push forward to
normalized volume on $K_\omega$. Indeed the two laws assign the
same weight to each finite tuple in their respective decompositions.
For normalized volume use measure-disjoint cylinders, and for the digit
law condition on its initial tuple. On each piece the two conditional
integrals of a continuous function differ by at most its oscillation
there, which tends uniformly to zero as the depth increases.
Intersections of distinct cylinders at the same depth form a countable
union of compact null sets, containing every multiply coded point.

For each prefix $\rev(w)$ its positive probability and independence
give a full-measure event of tails $\eta$ for which the translates
in $D_w+K_\eta$ are disjoint in measure. Intersect over all finite
words and fix one such tail with $|K_\eta|=m$. Translation continuity
in $L^1$ gives $|K_\eta\cap(K_\eta+v)|>0$ whenever $\|v\|<\rho$ for
some $\rho>0$. No two different tuples of any word can have sums
that close.

Conversely, place disjoint balls of radius $\rho/3$ about the addressed
sums of the reversed prefix and apply $B^{-t_s}$. There are
$|\det B|^{t_s}$ balls, so the total volume after contraction is
$|B(0,\rho/3)|$, where $B(x,r)$ denotes a Euclidean ball. By
\eqref{reverse} and the uniform bound on tails they lie in a
neighborhood of $K_\omega$ of radius tending to zero. This gives a
common positive lower bound.
\end{proof}

\begin{lemma}[Row bound]\label{row}
Assume uniform separation within words. For a word $w$ and a linear
subspace $W$ invariant under $B^{t(w)}$,
\begin{equation}\label{capacity}
          \#(D_w\cap(x+W))\le|\det(B^{t(w)}|_W)|.
\end{equation}
\end{lemma}
\begin{proof}
Write $D_w\cap(x+W)=x+E$ and $P=B^{t(w)}$. In $w^n$, take all
choices from this row. Subtract the common vector $\sum_{j<n}P^jx$.
This leaves $(\#E)^n$ separated points $\sum_{j=0}^{n-1}P^j v_j$ in
$W$, with $v_j\in E$. The balls of radius $\rho/3$ about them in
$W$ have disjoint images under $P^{-n}|_W$ inside a fixed bounded
set, since $\sum_{j\ge1}\|P^{-j}\|<\infty$. Comparing volumes and
taking $n$th roots gives \eqref{capacity}. For $W=0$ injectivity
already gives the bound one.
\end{proof}

\subsection{Sections with real shear}
Fix a nonzero invariant subspace $J$ for $B$ and choose a linear
splitting $J\oplus Y$, identifying $Y$ with the quotient. Write
\[
 B=\begin{pmatrix}C&E\\0&F\end{pmatrix},\qquad
 B^{-s}=\begin{pmatrix}C^{-s}&G_s\\0&F^{-s}\end{pmatrix}.
\]
Let $Y_i$ be the set of distinct projections of the digits in $D_i$.
Choose an actual first coordinate $a_{i,y}$ from each row over $y$.
The splitting we will use has the form
\begin{equation}\label{split}
 \begin{aligned}
 D_i&=\{(a_{i,y}+x,y): y\in Y_i,\ x\in X_{i,y}\},\\
 \#Y_i&=|\det F|^{k_i},\qquad \#X_{i,y}=|\det C|^{k_i}.
 \end{aligned}
\end{equation}
The quotient and row lists satisfy the bounds in \eqref{bounded}.
For the quotient use projection, and for the row observe that
$B^{-k_i}(x,0)=(C^{-k_i}x,0)$ is a difference of rescaled digits.

\begin{lemma}\label{sections}
Suppose \eqref{bounded} and \eqref{split} hold. Assume the quotient
bodies $\overline K_\omega=\sum_{j\ge1} F^{-t_j}Y_{\omega_j}$ have
positive typical volume. Suppose one periodic set $T_Y$ tiles almost
every quotient body under the weights $p_i$, and one periodic set $T_J$
tiles almost every row body under the i.i.d.\ law with weights
$p_i/\#Y_i$ on the pairs $(i,y)$. Then $T_J\times T_Y$ tiles almost
every $K_\omega$ at level one.
\end{lemma}

\begin{proof}
Choose $\omega$ and then a point $z$ by normalized volume in its
quotient body. For almost every fixed $\omega$, Lemma~\ref{minimum}
and its proof give a unique address $\mathbf y=(y_j)$ at almost every
$z$. Conditionally on $\omega$ the row labels are independent and
uniform in their respective $Y_{\omega_j}$. Under the joint law,
the probability of any prescribed finite sequence of pairs is
$\prod_j (p_{i_j}/\#Y_{i_j})$, with the product taken over the prescribed
positions. Thus the row hypothesis applies.

We justify the transfer of the almost sure statement to sections.
For a sequence of pairs let $U$ denote its row body. The set of
sequences for which $T_J$ fails to tile $U$ is Borel. It is the union,
over integer boxes $[-n,n]^{\dim J}$ in fixed coordinates, of the
events that the integral of
$\big|\sum_{t\in T_J}\one_U(x-t)-1\big|$ on the box is positive.
Membership is Borel by the compact-set continuity above, and the
sum is locally finite. By Fubini the bad addresses form a null
Borel set $B_\omega$ for the conditional product law for almost every
$\omega$.

Fix such a typical $\omega$. The continuous coding map
$\psi:\prod_jY_{\omega_j}\to\overline K_\omega$ sends this product
law to normalized quotient volume. Remove from the target the null
Borel union $N$ of intersections of distinct cylinders at each depth.
On $\psi^{-1}(\overline K_\omega\setminus N)$ the map is injective.
By the Lusin--Suslin theorem \cite[Theorem~15.1]{Ke}, the image of
$B_\omega\setminus\psi^{-1}(N)$ is Borel. Its full inverse image is exactly that restricted bad set,
by uniqueness, so the image has zero volume. Adjoining $N$ gives a
Borel null exceptional set of quotient points.

At every remaining point $z$ all lifts use the same $y_j$ and every
choice in their rows gives a lift. Hence, writing $i_j=\omega_j$,
\begin{equation}\label{slice}
 (K_\omega)_z=b(\omega,z)+U,\qquad
 \begin{aligned}
 b(\omega,z)&=\sum_{j\ge1}\pr_J B^{-t_j}(a_{i_j,y_j},y_j),\\
 U&=\sum_{j\ge1} C^{-t_j}X_{i_j,y_j}.
 \end{aligned}
\end{equation}
Keep the shear and the row representative together in the first
series. Its $j$th term has norm at most
$\|\pr_J\|D_*\|B^{-t_{j-1}}\|$, a summable bound even for unbounded
durations. For any displacement $b$ the tiling of $U$ gives
\begin{equation}\label{translate}
 \sum_{t\in T_J}\one_{U+b}(x-t)
   =\sum_{t\in T_J}\one_U((x-b)-t)=1
   \qquad\text{for almost every }x.
\end{equation}
For almost every ambient quotient point $w$ there is exactly one
$t_Y\in T_Y$ with $w-t_Y\in\overline K_\omega$. Exclude also the
countably many translates of the exceptional set just constructed.
The selected section satisfies \eqref{translate}, and the others
are empty. Fubini applied to the absolute tiling defect on bounded
boxes proves the assertion.
\end{proof}

If the factor complements lie in full lattices and have periods given
by integer multiples of those lattices, use their product lattice and
a common multiple of the two periods. For an integral conclusion we
will split along a primitive sublattice, extend its basis to an
integral basis, and obtain both factor complements in the respective
integer lattices. Formula~\eqref{translate} also shows that translating
each original list by the negative of a chosen digit preserves all
tiling assertions. For each history this merely translates its body
by a convergent series, by \eqref{bounded}.

\subsection{Reducing lattice problems to finitely many equal durations}\label{reduction}
In lattice coordinates $H=\Z^d$, put $Q_0=[0,1)^d$. For a bounded
Borel set $K$ define $C_K(u)=\{v\in H:u+v\in K\}$ for $u\in Q_0$.
Call a pattern essential if it occurs on a set of positive cell
measure. At $u+n$, for $a=\one_T$ with $T\subset H$, the sum in
\eqref{tiling} equals $\sum_{v\in C_K(u)}a(n-v)$. Intersecting the
full-measure events for all $n\in H$ shows that tiling is equivalent to
\begin{equation}\label{patterns}
            \sum_{v\in C}a(n-v)=1 \qquad(n\in H)
\end{equation}
for every essential $C$. In particular for $T=\pi_p^{-1}(S)$ these
equations count representations in $H/pH$ with multiplicity. They
force injectivity on each $C$ and give the finite factorization
\begin{equation}\label{modp}
       \pi_p(C)\oplus S=H/pH,\qquad \#C\,\#S=p^d .
\end{equation}
Here $\oplus$ means unique representation. Conversely, injectivity
and this factorization give \eqref{patterns} by lifting. The same
argument applies simultaneously to any family of patterns.

\begin{lemma}\label{equal}
Assume the equal-time integral theorem proved in
Section~\ref{integral}. If $BH\subset H$ and all $D_i$ lie in $H$
and satisfy \eqref{bounded}, injectivity of every address map gives
one periodic $T\subset H$ tiling all minimum-volume histories.
\end{lemma}
\begin{proof}
Injectivity gives separation in the lattice. Uniform boundedness makes
the family $\mathcal C_{\min}$ of essential patterns from all minimizing
histories finite. For each such $C$, choose a minimizing $\omega_C$
where $C$ has cell measure $c_C>0$. By Lemma~\ref{minimum} some
nonempty prefix $w_C$ ensures
$|K_{w_C\eta}\triangle K_{\omega_C}|<c_C$ for every continuation $\eta$.
Indeed, for any two bodies the measure where patterns change is at most
\[
 \int_{Q_0}\sum_{v\in H}|\one_K(u+v)-\one_{K'}(u+v)|\,du
      =|K\triangle K'|.
\]
Thus $C$ remains essential for every continuation of $w_C$.

Take $L=\lcm_C t(w_C)$ and repeat each $w_C$ to an outer word $v_C$
of duration $L$. Use the finite alphabet with expansion $B^L$ and
lists $D_{\rev(v_C)}$. The reversal in \eqref{reverse} preserves the
original bodies upon expansion of the blocks. Concatenated address
maps are injective by the original hypothesis. Give these letters
any positive probabilities. A common periodic integral complement
for almost every resulting history satisfies \eqref{patterns} for
each chosen $C$, since the corresponding initial block has positive
probability.
\end{proof}

\section{The common integral complement at equal times}\label{integral}

\begin{theorem}\label{equalintegral}
Let $A\in M_d(\Z)$ be expanding and $b=|\det A|$. For a finite
alphabet take lists $D_i$ of length $b$ in $H=\Z^d$, all durations
one. Assume every finite word has an injective address map. For
any full-support i.i.d.\ law there is one $T\subset H$ with
$T+pH=T$ for some integer $p\ge1$, tiling almost every history at
level one.
\end{theorem}

We argue by induction on $d$. The proof of this theorem uses the
section lemma but does not use Lemma~\ref{equal}. Translate each list
to contain zero. This preserves injectivity, and \eqref{translate}
will undo the translations. Integer separation gives $m>0$ by
Lemma~\ref{minimum}.

\subsection{A stationary binary solution}
Let $\mathcal C$ be the finite family of patterns of positive
probability under the product of the history law and volume in
$Q_0$. For every word $w$ and every $C\in\mathcal C$ the sum
$D_w+C$ is direct. Indeed, if $d+v=d'+v'$ for distinct pairs, then
$d\ne d'$, and for every $(\omega,u)$ with $C_{K_\omega}(u)=C$ the
point $u+d+v$ lies in both $d+K_\omega$ and $d'+K_\omega$. Fubini
would yield positive overlap for a positive-measure set of tails,
contrary to the cylinder disjointness for the prefix $\rev(w)$.

Take a random word $w$ in increasing powers of $A$, of length $n$,
and an independent tail $\omega$. Put
\[
 L_n=D_w+K_\omega=A^nK_{\rev(w)\omega},\qquad
 S_n=(L_n+[-1,1]^d)\cap H .
\]
On the compact space $\{0,1\}^H$ form the finite measures
\[
       \mu_n=\frac{1}{mb^n}\E\sum_{x\in S_n}\delta_{\one_{D_w-x}} .
\]
For fixed $v\in H$ and $c=2+\|v\|_\infty$ the inclusions
\[
 L_n\subset S_n+Q_0\subset (S_n\cup(S_n+v))+Q_0
                \subset L_n+[-c,c]^d
\]
bound $\#S_n$ between $|L_n|$ and $|L_n+[-c,c]^d|$. Also
\[
 \#(S_n\triangle(S_n+v))=2\big(\#(S_n\cup(S_n+v))-\#S_n\big)
 \le 2\big(|L_n+[-c,c]^d|-|L_n|\big).
\]
After applying $A^{-n}$, the central body has the original i.i.d.\
law by reversal. The added box shrinks to zero in diameter, so the
expected excess volume after scaling tends to zero by compactness
and bounded convergence. Hence the masses tend to one and each
fixed shift changes $\mu_n$ by $o(1)$ in total variation. By compactness a weak
subsequential limit $\mu$ is a shift-invariant probability. The
simultaneous packing inequalities
$\sum_{u\in C}a(n-u)\le1$ hold on every configuration in the
construction, by directness. They pass to the limit as closed
cylinder conditions.

Since zero is available in every list, $D_w\subset S_n$.
For a random configuration $a$ of law $\mu$, evaluating at one
and two sites gives
\begin{equation}\label{corr}
 \begin{aligned}
 \E_\mu a(0)&=1/m,\\
 m\E_\mu[a(0)a(v)]&=\nu(v)
   :=\lim_{n\to\infty} b^{-n}\E_w
      \#\{(u,u')\in D_w^2:u-u'=v\}.
 \end{aligned}
\end{equation}
For the second identity, the centers $x$ counted in $\mu_n$ are
exactly those with $x,x+v\in D_w$. Appending a high letter gives
$b$ disjoint copies of the old pairs by taking the same new digit
in both entries. Thus normalized counts increase and are bounded
by one, since $u'$ determines $u$. This proves existence of the
limit along the whole sequence.

By stationarity the mean packing count for $C$ is $\#C/m\le1$.
But $\int_{Q_0}\#C_{K_\omega}(u)\,du=|K_\omega|$, so the average
cardinality is $m$. Each $C\in\mathcal C$ therefore has size
$m\in\N$. Each packing count equals one almost surely, simultaneously
for all $C$ and all sites by countability. Conversely, any binary
solution of these simultaneous equations tiles almost every history
by \eqref{patterns} and Fubini.

\subsection{The recurrence for the same law}
On the dual torus $\widehat H=\R^d/\Z^d$ use Haar probability $dt$,
write $U=A^{\tr}$ and put $M_D(t)=\sum_{u\in D}e(t\cdot u)$.
By injectivity and orthogonality,
\[
             dP_n(t)=b^{-n}\E_w |M_{D_w}(t)|^2\,dt
\]
is a probability. Its Fourier coefficients converge to the even
function $\nu$ of \eqref{corr}. Density of trigonometric polynomials
gives weak convergence to a probability $P$. Expanding both squares
and using stationarity gives, for every finitely supported vector
of coefficients,
\begin{equation}\label{law}
 \int\left|\sum_v c_v e(t\cdot v)\right|^2dP(t)
   =m\,\E_\mu\left|\sum_v c_va(v)\right|^2 .
\end{equation}

For words $w,u$ of lengths $n,l$ the identity
$M_{D_{wu}}(t)=M_{D_w}(t)M_{D_u}(U^nt)$ gives
\begin{equation}\label{recur}
 \int g\,dP
 = b^{-2n}\sum_{|w|=n}p_w
    \int \sum_{U^nt=z}|M_{D_w}(t)|^2g(t)\,dP(z)
\end{equation}
for all bounded Borel functions $g$. In detail, first put $P_{n+l}$
on the left and $P_l$ on the right. One factor $b^{-n}$ normalizes
the first squared mask, and one averages over the $b^n$ lifts of
a Haar point under the covering $U^n$. For continuous $g$ the
sum over local inverse branches is continuous, so letting $l\to\infty$
proves the formula. The right side defines a finite Borel measure
by the local inverses and monotone convergence. Equality of measures
gives the stated Borel version.

For $S=\supp P$ this yields
\begin{equation}\label{support}
 US\subset S,\qquad
 U^nt\in S,\ M_{D_w}(t)\ne0\ \Longrightarrow\ t\in S
                    \quad (|w|=n).
\end{equation}
At $n=1$ the right side of \eqref{recur} is supported in the
closed set $U^{-1}S$. For the converse test, every neighborhood
of the indicated $t$ contains a smaller inverse branch on which the
mask modulus is bounded below by a positive constant. Its image
is a neighborhood of $U^nt$ of positive mass, and $p_w>0$.

\subsection{Torsion cosets and a returning component}\label{cosets}
Let $X$ be the common zero set on $\widehat H$ of all complex Laurent
polynomials vanishing on $S$. Subtract \eqref{patterns} at sites
$0$ and $v\ne0$ for any $C\in\mathcal C$. By \eqref{law},
\[
                  M_{-C}(t)(1-e(t\cdot v))=0\quad(t\in S).
\]
The polynomial is nonzero, so $X$ is proper. In fact
$M_{-C}(0)=m>0$, and taking $v$ through a lattice basis shows that a
punctured neighborhood of zero misses $X$.

We spell out the annihilator argument, combining Tijdeman's prime-dilation
method \cite{Tij} with the algebraic framework of Kari and Szabados
\cite[Lemmas~6--8]{KS} (see also \cite{GT}). On each finite support,
\eqref{law} identifies the space of relations on $S$ with the kernel
of the matrix whose rows are the binary patterns there having positive
$\mu$-probability. The kernel has a rational basis, which can be
scaled to integral vectors. By Noetherianity of the Laurent polynomial
ring, finitely many integral relations suffice to define $X$.

For such a relation $f(t)=\sum_v c_ve(t\cdot v)$ put
$N_f=\sum_v|c_v|$ and let $\ell$ be the product of primes at most
$N_f$, with empty product one. By stationarity and countability,
$\sum_v c_va(n+v)=0$ almost surely at all sites simultaneously.
Take the $p$-fold composition of this shift operator for a prime
$p>N_f$. Modulo $p$ the shifts commute and $c_v^p\equiv c_v$, giving
$\sum_v c_va(n+pv)\equiv0$. Its integer value has modulus at most
$N_f<p$, so it is zero. The coefficient bound is unchanged. Iterating
over prime factors and applying \eqref{law} again shows that
$f((1+\ell j)t)$ vanishes on $S$, hence on $X$, for every integer $j\ge0$.

For a point of $X$ group the terms by equal values of $e(\ell t\cdot v)$.
Varying $j$ gives a Vandermonde system in the distinct group values,
so the weighted sum of phases vanishes within each group. Dividing
by a base phase yields ratios that are $\ell$th roots of unity.
There are only finitely many partitions and assignments of these
ratios with zero weighted sum in each part. Each assignment prescribes
integer character equations with torsion right sides. Their union
for $f$ contains $X$ and lies in the zero set of $f$. Intersecting
these finite unions over the defining relations gives exactly $X$.
Smith normal form for each combined system expresses $X$ as a finite
union of torsion translates of connected subtori. Also $UX\subset X$,
since composition with $U$ preserves relations on $S$ by \eqref{support}.

If $\dim X=0$, take a common denominator $p$ of its finitely many
torsion points. For each $v\in pH$, equation \eqref{law} applied
to $1-e(t\cdot v)$ gives $a(0)=a(v)$ almost surely. Stationarity and
countability give all translates of all these period equations at
once, together with \eqref{patterns}. This gives the desired solution
and includes the base case $d=1$.

Suppose $\dim X>0$. Discard contained cosets and call the remaining
ones components. Restrictions of Laurent polynomials to a connected
coset form an integral domain, as is seen in torus coordinates. If a
coset is contained in none of a finite list of others, take for each
other coset a defining binomial vanishing on it and nonzero as a
function on the first. Their product cannot vanish identically on
the first coset. Thus the others cannot cover it.

Since $U$ has finite kernel, the image of a maximal-dimensional
component is a connected coset of the same dimension. It lies in
$X$, hence in a single component by the preceding argument. Equality
of dimensions gives equality of the cosets. Thus $U$ sends each
maximal-dimensional component onto a maximal-dimensional component.
Different components may have the same image. The finite directed
graph of these images contains a directed cycle. Choose $L$ on that
cycle, with $U^kL=L$ for some $k\ge1$. We have
\begin{equation}\label{dense}
       P(L)>0,\qquad S\cap L\ \text{is Laurent dense in } L .
\end{equation}
The latter means that any Laurent polynomial vanishing on $S\cap L$
vanishes identically on $L$. Otherwise multiply it by the separating
binomials for all other components. The resulting polynomial vanishes
on $S$ but fails to vanish identically on $L\subset X$. Likewise, if
$P(L)=0$, the closed union of the other components contains $S$,
and the product of the binomials alone gives a contradiction.

Group $k$ letters at a time, set $B=A^k$ and $U_B=B^{\tr}$, and use
all length-$k$ words in increasing powers with their product weights.
For histories reverse the letters inside each consecutive outer
block as in \eqref{reverse}. This gives exactly the same body and
the new letters are i.i.d. Equation~\eqref{recur} at lengths $kn$
is the blocked recurrence with the same $P$. From now on $i,w,p_i,D_i$
refer to blocked data.

Let $V\le H$ be the annihilator of the direction subtorus of $L$.
It is primitive since a character on a connected torus with finite
image is trivial. From $U_BL=L$ we get $BV\subset V$. Extend a
basis of $V$ to an integral splitting $H=V\oplus Y$. In the associated
coordinates,
\begin{equation}\label{blocks}
 \begin{gathered}
 B=\begin{pmatrix}C&E\\0&F\end{pmatrix},\qquad
 L=L_\alpha=\{(\alpha,\eta):\eta\in\widehat Y\},\qquad
 C^{\tr}\alpha=\alpha,\\
 Q=|\det C|,\qquad R=|\det F|,\qquad QR=|\det B|.
 \end{gathered}
\end{equation}
Here $0<\operatorname{rank}V<d$, both diagonal maps are expanding,
and $\alpha\in\widehat V$ is torsion.

\subsection{Missing inverse images and divisibility}
For a word of $n$ blocks put
\[
 D_{w,y}=\{x:(x,y)\in D_w\},\qquad
 c_{w,y}=\sum_{x\in D_{w,y}}e(\alpha\cdot x).
\]
By Lemma~\ref{row}, $\#D_{w,y}\le Q^n$. Write $\cO=\Z[\zeta]$ for
$\zeta=e(1/\ord(\alpha))$. We claim that for a single integer $s\ge0$
\begin{equation}\label{div}
                 c_{w,y}\in Q^{n-s}\cO\qquad(n\ge s)
\end{equation}
for all words and rows.

Let $E_n$ be the upper-right block of $B^n$. Write
$K_n(C)=\ker((C^{\tr})^n)$ on $\widehat V$ and similarly for $F$.
The inverse image of $L$ under $U_B^n$ consists of $L_\beta$ for
$\beta=\alpha+\delta$ with $\delta\in K_n(C)$. On $L_\beta$ the
second coordinate maps by
$\eta\mapsto E_n^{\tr}\beta+(F^{\tr})^n\eta$.
For any such $\beta$ the full inverse image of $S\cap L$ inside
$L_\beta$ is Laurent dense there. Indeed, using one representative
per class, write a polynomial in $\eta$ in the form
\[
     \sum_{u\bmod F^nY} e(u\cdot\eta)
                      f_u\big((F^{\tr})^n\eta\big).
\]
For a second coordinate $\theta$ in $S\cap L$ take one lift $\eta_0$
with $(F^{\tr})^n\eta_0=\theta-E_n^{\tr}\beta$. If the polynomial
vanishes at every $\eta_0+\gamma$, $\gamma\in K_n(F)$, orthogonality
of the characters indexed by $Y/F^nY$ gives
$f_u(\theta-E_n^{\tr}\beta)=0$ for every $u$. By \eqref{dense} and
translation of the polynomials, every $f_u$ is identically zero.

If $L_\beta\not\subset X$, multiply $M_{D_w}$ by a relation defining
$X$ with nonzero restriction to $L_\beta$. At a lift as above,
either the mask vanishes or the point belongs to $S$ by the blocked
form of \eqref{support}. The product thus vanishes on the full lift.
Density and the integral domain property imply
\begin{equation}\label{missing}
   L_\beta\not\subset X\quad\Longrightarrow\quad
                 M_{D_w}|_{L_\beta}\equiv0 .
\end{equation}

By maximal dimension only finitely many parallel $L_\beta$ lie in
$X$. Consequently the set
\[
 \left\{\delta\in\bigcup_{j\ge0}K_j(C):L_{\alpha+\delta}\subset X\right\}
\]
is finite. Choose $s$ with this set contained in $K_s(C)$, using
nesting. For $n\ge s$ define on $V/C^nV$
\[
 h(a)=\sum_{\substack{x\in D_{w,y}\\x\equiv a\bmod C^nV}}e(\alpha\cdot x).
\]
The phase at $\alpha$ weights actual digits and need not descend to
the quotient. For $\delta\in K_n(C)$ the Fourier sum
\[
 H(\delta)=\sum_a h(a)e(\delta\cdot a)
          =\sum_{x\in D_{w,y}}e((\alpha+\delta)\cdot x)
\]
is the coefficient of $e(y\cdot\eta)$ in $M_{D_w}(\alpha+\delta,\eta)$.
By \eqref{missing} it vanishes outside $K_s(C)$. Inversion gives
\[
        h(a)=Q^{-n}\sum_{\delta\in K_s(C)}H(\delta)e(-\delta\cdot a).
\]
Thus $h$ is constant on cosets of $C^sV/C^nV$, each of size $Q^{n-s}$.
Summing its values in $\cO$ proves \eqref{div}.

\subsection{Removing the fixed loss}
Fix one blocked letter $i$. The restriction of $M_{D_i}$ to $L$
is $f_i(\eta)=\sum_y c_{i,y}e(y\cdot\eta)$. Put $a_y=c_{i,y}/Q$ for
the finitely many occupied rows. Repeating $i$, using $E_0=0$ and
$C^{\tr}\alpha=\alpha$, gives
\begin{equation}\label{product}
 Q^{-n}M_{D_{i^n}}(\alpha,\eta)
 =\prod_{j=0}^{n-1}
       \left(\sum_y a_y e(\alpha\cdot E_j y)e(F^jy\cdot\eta)\right).
\end{equation}
Each factor has been divided by $Q$. Within any one factor the
exponents $F^jy$ are distinct, and the twists are units in $\cO$
since $E_jy\in V$. Distinct products of terms may still give the same
exponent.

Filter $\mathcal A=\cO[a_y:y\text{ occupied}]$ by the $\cO$-spans
$\mathcal A_j$ of products of at most $j$ generators, with
$\mathcal A_{-1}=0$. By \eqref{div} every coefficient of
\eqref{product} for $n\ge s$ belongs to $\mathcal A\cap Q^{-s}\cO$.
This additive subgroup of a finitely generated abelian group has a
finite generating set. All those generators belong to one
$\mathcal A_N$, so all the coefficients lie in $\mathcal A_N$.

In $\operatorname{gr}\mathcal A=\bigoplus_{j\ge0}\mathcal A_j/\mathcal A_{j-1}$
let $\bar a_y$ denote the degree-one classes. For $n>\max(N,s)$
replace each $a_y$ in the product by $\bar a_y$, keeping the twists
in degree zero. The product is zero, since its coefficients are the
degree-$n$ classes of the original coefficients. Reduce modulo any
prime ideal of the graded ring. If one $\bar a_y$ survives, every
factor is nonzero by distinctness of exponents and invertibility of
the twists, contradicting the domain property of the resulting
Laurent polynomial ring. Thus all $\bar a_y$ lie in the nilradical.
Indeed any nonnilpotent element survives modulo a prime obtained by
localizing at its powers and contracting a maximal ideal.

These finitely many nilpotents generate the graded ring over degree
zero. Every sufficiently long monomial contains a vanishing power
of some generator. Hence all high degree pieces vanish and the
filtration stabilizes. The ring $\mathcal A$ is therefore a finite
torsion-free $\Z$-module. Multiplication by $a_y$ on an integral
basis gives a monic integer equation for $a_y$ by Cayley--Hamilton.
Every complex conjugate has modulus at most $\#D_{i,y}/Q\le1$.
If $a_y\ne0$ its norm is a nonzero integer, so all conjugate moduli
equal one. Equality in the triangle inequality proves
\begin{equation}\label{fullrow}
 c_{i,y}=0\quad\text{or}\quad
 \#D_{i,y}=Q\ \text{and the phases }e(\alpha\cdot x)
             \text{ agree throughout the row}.
\end{equation}

\subsection{The mass of the component}
Call a projected digit active if $c_{i,y}\ne0$ and write $Y_i^+$ for
the active set. By \eqref{fullrow}, $\#Y_i^+\le R$. For
$w=i_0\ldots i_{n-1}$ put $Y_w^+=\sum_{j=0}^{n-1}F^jY_{i_j}^+$.
A fixed path of active choices gives $Q^n$ distinct full addresses,
all in one projected row. Two such paths with the same projection
would violate the row bound. Thus
\[
 \#Y_w^+=\prod_{j=0}^{n-1}\#Y_{i_j}^+,\qquad
 M_{D_w}(\alpha,\eta)=Q^n\sum_{y\in Y_w^+}\epsilon_y e(y\cdot\eta),
 \qquad |\epsilon_y|=1 .
\]
Indeed in the varying-letter version of \eqref{product} every path
using an inactive digit contributes zero.

A fixed bounded set contains $F^{-n}Y_w^+$ for all $w,n$ by expansion
and finiteness of the alphabet. It meets every translate of the
lattice $Y$ in at most $J_0$ points for some constant $J_0$. Thus
each residue class modulo $F^nY$ occurs at most $J_0$ times in $Y_w^+$.

Use $g=\one_L$ in the blocked recurrence \eqref{recur}. Only $z\in L$
can contribute since $U_B^nL=L$. For such $z$ let $\eta_0$ be the
second coordinate of one lift in $L$. All lifts in $L$ have second
coordinates $\eta_0+K_n(F)$. Summing the squared modulus over this
kernel gives $R^n$ times the sum of squared residue sums, by character
orthogonality. Hence
\begin{equation}\label{mass}
 \begin{aligned}
 &(QR)^{-2n}\sum_{\substack{t\in L\\U_B^nt=z}} |M_{D_w}(t)|^2\\
 &\qquad=R^{-n}\sum_{a\bmod F^nY}
       \left|\sum_{\substack{y\in Y_w^+\\y\equiv a\bmod F^nY}}
                         \epsilon_y e(y\cdot\eta_0)\right|^2
 \ \le\ J_0\frac{\#Y_w^+}{R^n}.
 \end{aligned}
\end{equation}
The last inequality is Cauchy--Schwarz in each class. Integration
and independence of the letters yield
\[
        0<P(L)\le P(L)J_0
            \left(\sum_i p_i\,\frac{\#Y_i^+}{R}\right)^n .
\]
A strict deficit in even one letter would make the right side tend
to zero. Hence every $\#Y_i^+=R$, exhausting all $QR$ digits.
All occupied rows are active, and the quotient lists have injective
address maps at every length.

For a fixed sequence of pairs $(i_j,y_j)$ subtract the chosen base
points in the rows as in \eqref{split}. A collision of the resulting
$C$-addresses would persist on restoring the common projected digits,
row representatives and shear contributions $E_jy_j$. This contradicts
injectivity in the original blocked system. Both lower-dimensional
systems therefore meet the induction hypotheses. Use weights $p_i$
on the quotient and $p_i/R$ on the pairs. Lemma~\ref{sections} combines
their integral complements in the adapted lattice basis. Taking a
common multiple of the periods, undoing the blocks and using
\eqref{translate} finishes the proof of Theorem~\ref{equalintegral}.
\qed

\begin{remark}[Components can merge]\label{merge}
For $A=\operatorname{diag}(3,2,2)$ take
\[
       D=\{(2r+s,s,2t):r=0,1,2,\quad s,t=0,1\}.
\]
In an address the last two coordinates determine the two bit strings,
and then the first determines the ternary string. At fixed bit strings
the first coordinate ranges over a translate of
$2\{0,\ldots,3^n-1\}$. The third is an independent even progression.
The normalized counts in \eqref{corr} at $e_1,2e_1,2e_3$ are
$0,1-3^{-n},1-2^{-n}$ respectively. The last two limits force
$e(2x)=e(2z)=1$ almost surely for $(x,y,z)$ of law $P$, by equality
in the triangle inequality. Hence $S$ and $X$ lie in
$\{0,1/2\}\times\T\times\{0,1/2\}$, and the first limit forces $S$
to meet $x=1/2$.

Forward invariance now gives $(1/2,y,0)\in S$ for some $y$. At the
lifts $(1/2,y',z')$ with $2y'=y$ and $z'=0,1/2$ the mask equals
$6(1-e(y'))$. Both lifts belong to $S$ whenever $y'\ne0$ by
\eqref{support}. Starting with $1/2$ if $y=0$, then halving nonzero
representatives on the circle $z'=0$, gives infinitely many points
on both circles. A nonzero one-variable Laurent polynomial cannot
vanish at infinitely many circle points. Thus both circles are
maximal-dimensional components of $X$, and both map onto the circle
with $z'=0$.
\end{remark}

\section{An invariant lattice for real digits}\label{layer}

Call an expansion \emph{nonresonant} if the quotient of any two
distinct complex eigenvalues is never a root of unity.

\begin{proposition}[Equal-time real layer lemma]\label{real-layer}
Let $M\in\GL_d(\R)$ be expanding and nonresonant, with $d\ge1$.
For a nonempty finite alphabet let each real list $D_i$ have length
$b=|\det M|$, all durations one. Assume uniform separation of
distinct addresses within words. There exist a nonzero $M$-invariant
real subspace $J$ and a full lattice $\Lambda$ in $J$ with
$M\Lambda\subset\Lambda$ such that \eqref{split} holds for $B=M$
and every difference of two digits in the same row belongs to
$\Lambda$.
\end{proposition}

We prove the proposition in several steps. We first obtain equations
on characters from actual tilings. A limiting measure on a compact
group then gives a rational space and a lattice with positive
annihilator mass. The last step must recover equations at each
integer dual vector, even though the preceding measure argument
gives them only almost everywhere.

\subsection{A nested family of finite packings}
Fix any full-support i.i.d.\ law, so $m>0$ by Lemma~\ref{minimum}.
Draw a past sequence $i_1,i_2,\ldots$ in increasing powers of $M$.
Conditionally on the sequence choose independent uniform digits
$d_j\in D_{i_j}$, once for all depths. For $w=i_1\ldots i_n$ let
\[
 s_n=\sum_{j=1}^n M^{j-1}d_j,\qquad
 J_n=D_w-s_n,\qquad J_\infty=\bigcup_{n\ge1}J_n .
\]
The chosen digit $d_{n+1}$ gives a copy of $J_n$ in $J_{n+1}$.
Each $J_n$ contains zero and is $\rho$-separated. Nesting therefore
makes $J_\infty$ separated with the same constant. Uniformity and
injectivity give the increasing sequence of measures
\begin{equation}\label{comb}
 \nu_n=\E\delta_{J_n}
     = b^{-n}\E_w\sum_{u,v\in D_w}\delta_{u-v}
       \ \uparrow\ \nu=\E\delta_{J_\infty}.
\end{equation}
Here $\nu$ is carried by the countable union of the finite word
difference sets, and $\nu\{0\}=1$. A uniform bound on the number
of separated points in a unit ball makes $\nu$ translation bounded,
that is, $\sup_x\nu(B(x,1))<\infty$.

Take an independent i.i.d.\ future $\omega$. We claim
\begin{equation}\label{physical}
       \one_{K_\omega}*\delta_{J_\infty}=1
       \quad\text{almost everywhere, almost surely}.
\end{equation}
For almost every future all $D_w+K_\omega$ have disjoint pieces in
measure, by the reversed-prefix argument in Lemma~\ref{minimum}.
Translation by $-s_n$ gives packing by $J_n$, hence packing by
$J_\infty$ by nesting.

For coverage, given the instruction sequences choose $z$ by normalized
volume on $K_\omega$, independently of the past digits. Given the
instructions, $z+s_n$ is uniform on
$D_w+K_\omega=M^n K_{\rev(w)\omega}$, since the $b^n$ translates
are disjoint in measure and equally likely. Put $K'=K_{\rev(w)\omega}$.
For fixed $u$ the conditional probability that $z+u$ misses
$K_\omega+J_n$ is
\[
 \frac{|(K'+M^{-n}u)\setminus K'|}{m}
 \le \frac{|(K'+M^{-n}u)\triangle K'|}{m}.
\]
The law of $K'$ is the original law by reversal. The mean of the last
quantity tends to zero by translation continuity in $L^1$ and bounded
convergence. If all bodies lie in $B(0,R_0)$, then for each realization
\[
 |B(0,R)\setminus(K_\omega+J_n)|
 \le \int_{B(0,R+R_0)}\one_{\{z+u\notin K_\omega+J_n\}}\,du .
\]
Take expectations and use bounded convergence on the enlarged ball.
By nesting, the expected uncovered volume for $J_\infty$ is zero.
Taking integer $R\to\infty$ proves \eqref{physical}.

Use the Fourier convention
$\widehat f(\xi)=\int f(x)e(-\xi\cdot x)\,dx$ and the corresponding
transform of tempered distributions. The finite transforms
\[
 \widehat{\nu_n}(\xi)
    = b^{-n}\E_w\left|\sum_{u\in D_w}e(-\xi\cdot u)\right|^2
\]
are nonnegative. Translation boundedness makes every Schwartz function
absolutely integrable against $\nu$. Thus domination in \eqref{comb}
gives convergence on Schwartz tests and $\lambda=\widehat\nu$ is a
positive distribution, hence a positive Radon measure. It too is
translation bounded. For $\psi\in C_c^\infty(\R^d)$ nonnegative
and at least one on the unit ball,
\[
  \lambda(B(x,1))
   \le\int\psi(\xi-x)\,d\lambda(\xi)
   \le\int|\widehat\psi(y)|\,d\nu(y)<\infty ,
\]
uniformly in $x$, since translating the test only introduces a phase.

\subsection{Dilating the finite factors before averaging}\label{dilation}
For a future with first $r$ letters $i_1,\ldots,i_r$ (now in outer
order) expand \eqref{physical} using disjointness of the cylinders.
With $E_j=M^{-j}D_{i_j}$ this gives
\begin{equation}\label{factors}
 \delta_{E_1}*\cdots *\delta_{E_r}*
 \one_{M^{-r}K_{\sigma^r\omega}}*\delta_{J_\infty}=1 .
\end{equation}
Fix one factor, writing $Tg=\sum_{a\in E_j}g(\,\cdot-a)=1$.
The other factors give a locally finite sum of indicators, so $g$
is nonnegative and integer valued. Each summand of $Tg$ is at most
one almost everywhere, hence so is $g$. For any prime $p>b$,
\[
 T^p g=b^{p-1}\equiv1\pmod p,\qquad
 T^p g(x)\equiv\sum_{a\in E_j}g(x-pa)\pmod p .
\]
The first identity follows by applying $T$ to constants, then using
Fermat's theorem. The second follows by expanding the commuting
shifts modulo $p$. All identities hold off a null set since only
finitely many translates are involved. The dilated sum is an integer between $0$ and $b<p$, so it equals one
(compare Tijdeman \cite{Tij}).

Set $L=\prod_{p\le b,\ p\ {\rm prime}}p$. Every integer $1+Lu$ with
$u\ge0$ integral has only prime factors exceeding $b$. The argument
can be repeated, since at each step the remaining factors still
produce a nonnegative integer-valued function. We may thus replace
$E_j$ by $(1+Lu_j)E_j$ independently at all positions. Intersect
the full-probability events for the countably many prefix lengths
and dilation tuples. Only now average over the past, which is
independent of the future. By Fubini on bounded sets and the uniform
local bound on the combs, for almost every future,
\begin{equation}\label{averaged}
 \delta_{(1+Lu_1)E_1}*\cdots *\delta_{(1+Lu_r)E_r}*
 \one_{M^{-r}K_{\sigma^r\omega}}*\nu=1
\end{equation}
for all the indicated choices.

\subsection{A partition with vanishing sums}
Write $\chi_\xi(x)=e(\xi\cdot x)$. Fix $\xi\in\supp\lambda\setminus\{0\}$
and prescribe an arbitrary future path. Choose $r$ so large that
$\|\xi\|R_0\|M^{-r}\|<1/4$. For any tail of positive volume the transform
of its contracted indicator at $\xi$ is then nonzero, since the phases
have positive real part. The prescribed prefix of length $r$ has
positive probability. We can choose a future with that prefix for which
\eqref{averaged} holds and the tail has positive volume.

Transform \eqref{averaged}. The compactly supported factors have a
continuous product of transforms, and this product times $\lambda$
is $\delta_0$. Off the origin the product therefore vanishes on
$\supp\lambda$. At our $\xi$ this implies, after conjugation,
\[
       \prod_{j=1}^r
       \sum_{f\in D_{i_j}}\chi_\xi(M^{-j}f)^{1+Lu_j}=0
                           \qquad (u_j\in\Z_{\ge0}).
\]
If each position admitted a dilation giving a nonzero factor, those
choices could be made simultaneously. Hence one position $j$ gives
zero for all its dilations. Group the numbers $\chi_\xi(M^{-j}f)$
by their $L$th powers. With $a$ ranging over the distinct powers and
$S_a$ the sum in its group, we have $\sum_a a^uS_a=0$ for every
$u\ge0$. For $k$ groups the equations with $0\le u<k$ give an
invertible Vandermonde matrix, whence every $S_a=0$.

For a character $\chi$ defined on the relevant differences, call a
partition of $D_{i_j}$ into nonempty parts $C$, with a base point
$c\in C$ in each, a \emph{witness at $j$} if in every part
\begin{equation}\label{witness}
   \chi(M^{-j}(f-c))^L=1\quad(f\in C),\qquad
   \sum_{f\in C}\chi(M^{-j}(f-c))=0 .
\end{equation}
Division by each base phase gives such a witness for $\chi_\xi$.
Some relative phase differs from one, so for some difference
$\delta=f-c\ne0$,
\begin{equation}\label{offset}
                  L\xi\cdot M^{-j}\delta\in\Z\setminus\{0\}.
\end{equation}

\subsection{Passing to the dual of a countable group}
Give the countable rational vector space
\[
 G=\spanop_{\Q}\{M^ju:u\in D_i,\ i\in I,\ j\in\Z\}
\]
the discrete topology. Its dual $\widehat G$ is a compact metrizable
group of circle-valued characters. Let $\phi$ be a nonnegative smooth
function of integral one supported in the unit ball. Define $P_R$
on $\widehat G$ as the image of $R^{-d}\phi(\xi/R)\,d\lambda(\xi)$
under $\xi\mapsto\chi_\xi|_G$. For $x\in G$, Fourier duality gives
\begin{equation}\label{smooth}
 \int_{\widehat G}\chi(x)\,dP_R(\chi)
      =\int_{\R^d}\widehat\phi(R(y-x))\,d\nu(y)
       \longrightarrow\nu\{x\}.
\end{equation}
On the unit ball about $x$ use bounded convergence and
$\widehat\phi(0)=1$. Outside it rapid decay gives a bound by
$C_N R^{-N}\|y-x\|^{-N}$ for $R\ge1$. This is integrable with
respect to the translation-bounded measure for $N>d+1$.
At $x=0$ the masses thus tend to one. Density of character polynomials
and compactness give weak convergence to a probability $P$ on
$\widehat G$ with the coefficients in \eqref{smooth}.

For one fixed path let $W_h$ consist of characters having a witness
at a position $j\le h$. This is a finite union of closed systems of
equations, over the positions, partitions and base points. For
$R\ge1$ and fixed $j$ and nonzero digit difference $\delta$, at most
$2\lfloor LR\|M^{-j}\delta\|\rfloor$ hyperplanes in \eqref{offset}
meet $B(0,R)$. Their individual intersections with the ball can
each be covered by $O(R^{d-1})$ unit balls, hence have $\lambda$-mass
$O(R^{d-1})$ uniformly. If $\xi\ne0$ in the support gives no witness
by $h$, it satisfies \eqref{offset} at some later position. Summing
over the finitely many differences and including the origin separately,
\[
 P_R(\widehat G\setminus W_h)
       \le C_1 R^{-d}+C_2\sum_{j>h}\|M^{-j}\|.
\]
For the closed set $W_h$ we have $P(W_h)\ge\limsup_{R\to\infty}P_R(W_h)$.
Letting $h\to\infty$ proves existence of a witness almost surely.
Intersect the resulting events over the countable family of all
eventually constant paths. This family includes every constant path
and is closed under prepending any finite word.

\subsection{Annihilators and rational dimension}
For a finitely generated subgroup $\Gamma\le G$, put
$[\Gamma]=\{\chi:\chi(u)=1\text{ for every }u\in\Gamma\}$.
Take a free basis $v_1,\ldots,v_r$ and the integer boxes
$Q_n=\{\sum_j a_jv_j:a_j\in\Z,\ |a_j|\le n\}$. The average of
$\chi(u)$ over $Q_n$ is a product of normalized geometric sums and
converges to $\one_{[\Gamma]}(\chi)$. Bounded convergence and
\eqref{smooth} give, for all $x\in G$,
\begin{equation}\label{annih}
 a_\Gamma(x):=\int_{[\Gamma]}\chi(x)\,dP(\chi)
       =\lim_{n\to\infty}\frac{1}{\#Q_n}\sum_{u\in Q_n}\nu\{x+u\}
       \ge0 .
\end{equation}
If $l=\dim_\R\spanop_\R\Gamma<r$, a ball of radius $O(n+1)$
in this $l$-dimensional space contains $Q_n$ and needs only
$O((n+1)^l)$ unit balls. Its points in $Q_n$ are distinct. Taking
$x=0$ in \eqref{annih} and dividing by $(2n+1)^r$ shows
$P([\Gamma])=0$.

For $\chi\in\widehat G$ put
\[
 H_\chi=\{x\in G:\chi(x)\text{ has finite order}\}.
\]
It is a rational subspace, since a circle element with a torsion
positive integral power is torsion. Take a finite list in $G$ that is linearly
independent over $\Q$ and dependent over $\R$. If its entries lie in
$H_\chi$, a common positive integer multiple of the list generates a
group annihilated by $\chi$. The preceding rank bound applies to
every such multiple. There are only countably many lists and
multiples. Thus almost surely every rationally independent list in
$H_\chi$ is linearly independent over $\R$, and $\dim_\Q H_\chi\le d$.
By \eqref{witness} this dimension is positive almost surely, since
some $M^{-j}(f-c)\ne0$ has a torsion value.

\subsection{A Fej\'er estimate and a stable lattice}
There are countably many finite-dimensional rational subspaces
of $G$, each specified by a finite basis. The events $H_\chi=V$
are measurable by testing membership on the countable group.
Choose $V$ of greatest dimension among those with positive probability.
On a positive-probability subset of $H_\chi=V$ one integer kills the
orders of the values on a fixed rational basis of $V$, by countability.
Multiply the basis by this integer and let $\Lambda_0$ be its integer
span. By the independence just proved it is a full lattice in
$U=\spanop_\R V$, and $c=P([\Lambda_0])>0$.

Every commensurate lattice in $V$ also has positive annihilator
mass. Indeed, if $\Gamma\supset\Lambda_0$ has finite index $l$,
averaging the characters of $\Gamma/\Lambda_0$ on $[\Lambda_0]$
gives
\[
       P([\Gamma])=\frac1l
       \sum_{u\bmod\Lambda_0,\ u\in\Gamma}a_{\Lambda_0}(u)
                      \ge\frac cl .
\]
All terms are nonnegative by \eqref{annih}. For any commensurate
lattice apply the inequality to its sum with $\Lambda_0$, whose
annihilator lies in both annihilators. On each of these events
$H_\chi$ contains $V$ and hence equals $V$ almost surely by maximality
and countability.

For positive $n,l$, independence of the first $n$ and next $l$
instructions and the formula for pairs in \eqref{comb} give
$\nu_{n+l}=\nu_n*(M^n)_*\nu_l$. Keep the single contribution from
$x$ and $M^ny$ at $x+M^ny$ and let $l\to\infty$. This yields
\[
          \nu\{x+M^ny\}\ge \nu_n\{x\}\nu\{y\}\quad(x,y\in G).
\]
Average over $y$ in basis boxes of $\Lambda_0$. Their $M^n$-images
are basis boxes of $M^n\Lambda_0$, so \eqref{annih} gives
\begin{equation}\label{lowhigh}
             a_{M^n\Lambda_0}(x)\ge c\,\nu_n\{x\}.
\end{equation}

Write $A_n=[M^n\Lambda_0]$ for $n\ge0$. For a \emph{fixed} basis box
$Q$ of $\Lambda_0$ let
\[
 p_Q(\chi)=\left|\frac{1}{\#Q}\sum_{u\in Q}\chi(u)\right|^2 .
\]
We have $\one_{A_0}\le p_Q\le1$. Expanding the square on $A_n$
and using \eqref{lowhigh} gives the Fej\'er lower bound
\begin{equation}\label{fejer}
 \begin{aligned}
 P(A_0\cap A_n)
   &=\int_{A_n}p_Q\,dP-\int_{A_n}(p_Q-\one_{A_0})\,dP\\
   &\ge \frac{c}{(\#Q)^2}\sum_{u,v\in Q}\nu_n\{u-v\}
               -\int(p_Q-\one_{A_0})\,dP .
 \end{aligned}
\end{equation}
First let $n\to\infty$ with $Q$ fixed. The finite sum with its
prefactor tends to $c\int p_Q\,dP$ by \eqref{comb} and
\eqref{smooth}. Now exhaust $\Lambda_0$ by basis boxes.
Then $p_Q\to\one_{A_0}$ pointwise by geometric averaging. Bounded
convergence sends the first term to $c^2$ and the error to zero.
In particular
\[
 \liminf_{n\to\infty}P([\Lambda_0+M^n\Lambda_0])\ge c^2 .
\]
For every sufficiently large $n$ the event has probability at least
$\varepsilon=c^2/2$. On it $H_\chi=V$ almost surely and contains
$M^nV$. Equal rational dimensions give $M^nV=V$ for every such $n$.
Taking two consecutive powers shows that $MV=V$, hence $MU=U$.

It remains to control denominators. For $0\ne v\in G$, the segment
from $-nv$ to $nv$ needs at most $C(1+n\|v\|)$ unit balls. Use
\eqref{annih} with $\Gamma=\Z v$ and divide this mass bound by
$2n+1$ to obtain
\[
                        P([\Z v])\le C'\|v\| .
\]
Thus every nonzero vector of $\Lambda_0+M^n\Lambda_0$ for large $n$
has norm at least $\varepsilon/C'$. Representatives for its quotient
by $\Lambda_0$ may be chosen in one bounded fundamental cell of
$\Lambda_0$ in $U$. They are pairwise separated by this lower bound,
so packing gives a uniform integer bound $I_0$ on the indices.
Multiplication by $I_0!$ sends every such sum into $\Lambda_0$.
The finitely many earlier powers have rational matrices on $V$ in
the chosen basis. Clearing their denominators as well gives an
integer $a\ge1$ such that
\[
        \Lambda_0\subset\Lambda_1:=\sum_{n\ge0}M^n\Lambda_0
                   \subset a^{-1}\Lambda_0 .
\]
This sum of subgroups is a full lattice and
$M\Lambda_1\subset\Lambda_1$. Divide $\Lambda_1$ by one more positive
integer so that the resulting lattice $\Lambda$ contains all the
finitely many differences in $\bigcup_i((D_i-D_i)\cap V)$.
We retain $M\Lambda\subset\Lambda$ and $P([\Lambda])>0$ by
commensurability.

\subsection{From positive density near the identity to Haar measure}
Put $\Delta=\bigcup_{j\ge0}M^{-j}\Lambda$ and
$K^*=\widehat{\Delta/\Lambda}$, taking the quotient group discrete.
The union is increasing, lies in $V$, and $M\Delta=\Delta$.
Restriction pushes the finite measure $P|_{[\Lambda]}$ to a measure
$\tau$ on $K^*$. Its coefficient at $x+\Lambda$ is $a_\Lambda(x)$
from \eqref{annih}.

These coefficients are absolutely summable. To see this, take
any finite collection $x_1,\ldots,x_t$ of distinct class representatives
in a fixed bounded cell of $\Lambda$. For a common basis box $Q_n$
of $\Lambda$ the points $x_j+u$, $u\in Q_n$, are all distinct.
They lie in a ball in $U$ of radius $O(n+1)$ with constant independent
of $t$ and the chosen classes. If $r=\dim U$, a cover by
$O((n+1)^r)$ unit balls bounds
\[
 \sum_{j=1}^t\sum_{u\in Q_n}\nu\{x_j+u\}\le C(n+1)^r .
\]
Divide by $(2n+1)^r$ and let $n\to\infty$ in \eqref{annih}.
The resulting uniform bound on all finite sums of nonnegative
coefficients proves summability. By uniform convergence and uniqueness
of Fourier coefficients, $\tau$ has continuous density
\[
          f(\eta)=\sum_{x+\Lambda\in\Delta/\Lambda}
                        a_\Lambda(x)\overline{\eta(x+\Lambda)}
\]
with respect to Haar probability. At the identity $f(1)\ge
a_\Lambda(0)=P([\Lambda])>0$.

For almost every $\chi$ on $[\Lambda]$, any difference $\delta$ used
within a part of a witness satisfies $M^{-j}\delta\in H_\chi=V$.
Since $MV=V$ we have $\delta\in V$, and our enlargement puts
$\delta\in\Lambda$. Such witnesses depend only on the restriction
to $\Delta/\Lambda$. Below we write $\eta(x)$ for $\eta(x+\Lambda)$
when $x\in\Delta$. A \emph{$\Lambda$-witness} requires that every
within-part difference belong to $\Lambda$, and uses \eqref{witness}
on this quotient.

The open subgroups
\[
         K_s^*=\{\eta\in K^*:\eta|_{M^{-s}\Lambda/\Lambda}=1\}
\]
form a neighborhood base at the identity, since the increasing
finite groups $M^{-s}\Lambda/\Lambda$ exhaust $\Delta/\Lambda$.
Choose $s$ with $f>0$ on $K_s^*$. The simultaneous witness assertion
for $\tau$ then holds for normalized Haar-almost every element of
$K_s^*$. Prepend the same fixed $s$ letters to every eventually
constant path. In positions $j\le s$ all allowed relative phases
equal one, so no witness occurs there. The map
\[
  \Phi_s:K_s^*\longrightarrow K^*,\qquad
              (\Phi_s\eta)(x)=\eta(M^{-s}x)
\]
is well defined on classes because $\eta$ kills $M^{-s}\Lambda$.
Its inverse sends $\theta$ to $x\mapsto\theta(M^sx)$, which is
trivial on $M^{-s}\Lambda$. These continuous isomorphisms preserve
normalized Haar measure. A witness after the prefix becomes one for
$\Phi_s\eta$ at the corresponding position of the original path.
We conclude that
\begin{equation}\label{haar}
 \begin{gathered}
 \text{for Haar-almost every }\eta\in K^*,\ \text{every eventually
 constant path}\\
 \text{has a }\Lambda\text{-witness for }\eta .
 \end{gathered}
\end{equation}

\subsection{Nonresonance and avoidance of finitely many hyperplanes}\label{avoidance}
Write $\Lambda^*=\{z\in U^*:z(\Lambda)\subset\Z\}$. We need witnesses
for the particular characters $\chi_z(x)=e(z(x))$ on $\Delta/\Lambda$
with $0\ne z\in\Lambda^*$. These form a countable family, so
\eqref{haar} alone gives no such conclusion.

Suppose some $z\ne0$ has no $\Lambda$-witness along the constant path
with letter $i_0$. Define
\begin{equation}\label{smaller}
 U'=\bigcap_{j\ge0}\ker(zM^{-j}|_U),\qquad
 \Lambda'=\Lambda\cap U',\qquad
 D_0=\bigcup_i((D_i-D_i)\cap\Lambda).
\end{equation}
Here and below the powers on $U$ are restrictions. The first $\dim U$
equations defining $U'$ suffice by Cayley--Hamilton for $M^{-1}|_U$.
They are rational in lattice coordinates, so $\Lambda'$ is a full
lattice in $U'$. The equation at $j=0$ makes $U'$ proper.
By definition $M^{-1}U'\subset U'$, and invertibility and equal
dimensions give $MU'=U'$.

For any fixed $h\ge1$ there are arbitrarily large integers $m$ with
\begin{equation}\label{avoid}
         zM^{-m-r}\delta\ne0
       \qquad(1\le r\le h,\ \delta\in D_0\setminus U').
\end{equation}
We prove this directly. If $T$ is invertible and nonresonant then
\begin{equation}\label{algebra}
                     \R[T^a]=\R[T]\quad(a\in\N,\ a\ge1).
\end{equation}
Indeed distinct eigenvalues remain distinct under the power map.
At a nonzero eigenvalue $\lambda$ the derivative $a\lambda^{a-1}$
is nonzero. On a Jordan block the nilpotent part of the power is
therefore the old nilpotent part times an invertible polynomial in
it. The largest block sizes persist. The minimal polynomial degrees
are equal, so the inclusion of algebras is an equality by dimension.
This applies also to the inverse, restrictions to invariant spaces,
and the corresponding dual actions.

Finite unions of real linear subspaces satisfy the descending chain
condition. A subspace cannot be covered by finitely many proper
subspaces, since the product of nonzero linear forms vanishing on
the respective proper subspaces is a nonzero polynomial. For a chain
starting in one subspace, the first proper cut thus leaves a finite
union of spaces of smaller dimension. Intersect the rest of the
chain with each piece and use induction on dimension. The same
argument applied separately to finitely many initial pieces proves
the assertion in general. Finite intersections are again finite
unions of subspaces. Consequently any set has a smallest containing
union of this kind, by minimality and intersection.

Take these closures for the tails $\{zM^{-m}|_U:m\ge n\}$.
They stabilize to a union $Z$. The invertible linear map
$R:w\mapsto wM^{-1}$ carries each tail closure onto the next, since
both it and its inverse preserve finite unions of subspaces.
Hence $RZ=Z$. The maximal subspaces of $Z$ are precisely its
irredundant pieces by the noncovering assertion. Here bijectivity
on $Z$ gives a permutation of these pieces. Each is invariant under
some $R^a$ and therefore under $R$ by \eqref{algebra}, as well as
under $R^{-1}$ by dimension. Each piece contains a point of any
sufficiently late tail, since otherwise removing it would contradict
minimality. It therefore contains the whole orbit.

If \eqref{avoid} failed for all sufficiently large $m$, a tail and
hence its closure would lie in the finite union of hyperplanes
$\{w:wM^{-r}\delta=0\}$ indexed there. One of these hyperplanes
would contain an entire piece and thus the orbit. This gives
$zM^{-j}(M^{-r}\delta)=0$ for every $j\ge0$. Hence
$M^{-r}\delta\in U'$ and $MU'=U'$ imply $\delta\in U'$, a contradiction.

\subsection{Descent at an exceptional character}
Continue with the failed constant path of \eqref{smaller}.
Let $q=|\det(M|_U)|$, an integer greater than one, and choose
$\eta$ by Haar probability on $K^*$. Fix $h$. By \eqref{avoid}
and exponential decay of inverse powers, we may choose $m$ so that
\begin{equation}\label{smallphase}
      0<|zM^{-m-r}\delta|<\frac{1}{Lq^h}
       \qquad(1\le r\le h,\ \delta\in D_0\setminus U').
\end{equation}
Twist the character by setting
\[
                    \chi(x)=\chi_z(x)\eta(M^mx).
\]
On $\Delta/\Lambda$, multiplication by $M^m$ is onto since
$M\Delta=\Delta$. Its kernel is $M^{-m}\Lambda/\Lambda$ of order
$q^m$. Composition with $M^m$ therefore takes Haar probability to
normalized Haar probability on $K_m^*$, as also follows from the
inverse of $\Phi_m$. The law of $\chi$ is normalized Haar on the open
coset $\chi_z K_m^*$, absolutely continuous with respect to Haar on
$K^*$. Thus \eqref{haar} applies to $\chi$ simultaneously on all
paths $i_0^m\omega$ with $\omega$ eventually constant.

At a position $j\le m$, for each allowed difference $\delta$ the
random factor $\eta(M^{m-j}\delta)$ is one. The deterministic phases
are exactly those of the failed constant path. There is no witness
there. At position $m+r$ a relative phase is
\[
              e(zM^{-m-r}\delta)\,\eta(M^{-r}\delta).
\]
In a lattice basis the adjugate formula gives
$q^r M^{-r}\Lambda\subset\Lambda$, so the second factor has order
dividing $q^r$. For $1\le r\le h$ and $\delta\notin U'$ the first
condition in \eqref{witness} would require
\[
              zM^{-m-r}\delta+\frac{a}{q^r}\in L^{-1}\Z
                 \quad\text{for some }a\in\Z .
\]
Multiplying by $Lq^h$ contradicts \eqref{smallphase}. Thus every
witness in these $h$ positions uses only differences in $\Lambda'$.
For those differences $zM^{-m-r}\delta=0$ by definition. The witness
becomes a witness for $\eta$ at position $r$ of $\omega$.

We bound later witnesses uniformly in $m$ and in the continuation.
For $0\ne\delta\in D_0$ let $n_{r,\delta}$ be the order of
$M^{-r}\delta+\Lambda$ in $\Delta/\Lambda$. Haar evaluation at this
element is uniform on the $n_{r,\delta}$th roots of unity. Indeed its
$k$th moment vanishes unless $n_{r,\delta}\mid k$, by character
orthogonality. Even after the deterministic twist at most $L$ values
can have $L$th power one. A witness uses at least one nonzero
difference. Hence the probability of a witness beyond $m+h$ on
\emph{any} continuation is at most
\begin{equation}\label{late}
 \varepsilon_h=\sum_{r>h}\sum_{0\ne\delta\in D_0}
                       \frac{L}{n_{r,\delta}}\longrightarrow0 .
\end{equation}
Indeed $n_{r,\delta}M^{-r}\delta$ is a nonzero lattice vector. If
$\ell_0$ is the shortest nonzero length in $\Lambda$, then
$n_{r,\delta}\ge\ell_0/\|M^{-r}\delta\|$, and the bound follows by
summability of $\|M^{-r}\|$.

Let $A_h'$ be the event for $\eta$ that \emph{every} eventually
constant path $\omega$ has a witness by $h$ using differences in
$\Lambda'$. This event is measurable, does not involve $m$, and
increases with $h$. For the choice of $m$ made at that $h$,
\eqref{haar} and \eqref{late} give $\Prob(A_h')\ge1-\varepsilon_h$.
In particular $U'\ne0$, since witnesses need a nonzero difference.
The inclusion
\[
   \Delta'/\Lambda'\hookrightarrow\Delta/\Lambda,
       \qquad \Delta'=\bigcup_{j\ge0}M^{-j}\Lambda',
\]
is injective since $\Delta'\subset U'$ and $\Lambda\cap U'=\Lambda'$.
Restriction of Haar probability to the dual of this subgroup gives
Haar probability there. In fact all nontrivial Fourier coefficients
still vanish by injectivity. As $h$ increases the events $A_h'$
therefore prove \eqref{haar} on the smaller space, even with a common
finite witness bound for the test paths at almost every character.

The descent uses only \eqref{haar}, nonresonance, expansion and the
stable lattice. These properties persist, since $MU'=U'$ and
$M\Lambda'\subset\Lambda'$. Each failure decreases the dimension
strictly while leaving it positive. We end with a nonzero space $J$
and a full stable lattice, again called $\Lambda$, for which every
$0\ne z\in\Lambda^*$ has a $\Lambda$-witness along every constant path.

\subsection{Counting lattice classes before real rows}
Fix a letter $i$ and an occupied digit class $C=D_i\cap(c+\Lambda)$
with $c\in D_i$. For every nonzero $z\in\Lambda^*$ take a witness
at some position $j$ of the constant path $i,i,\ldots$. Each part
of the partition lies in a single lattice class. For each part in
$C$ with base point $c'$ multiply its zero sum by
$e(zM^{-j}(c'-c))$. Summing gives
\[
                      \sum_{f\in C}e(zM^{-j}(f-c))=0 .
\]
Consider independent uniform digits $X_k$ in $C-c$. The law of
$\sum_{k\ge1} M^{-k}X_k$ on $J/\Lambda$ has zero Fourier coefficient
at each such $z$, because the $j$th factor vanishes in every finite
product of length at least $j$. Passage to the limit by bounded
convergence gives Haar probability by uniqueness.

The compact set $K_C=\sum_{k\ge1}M^{-k}(C-c)$ thus projects onto
the torus, since its compact image has full Haar measure. It has
positive volume in $J$, as a fundamental cell is covered by its
lattice translates. The first-level inclusion, in fact equality,
$MK_C=K_C+(C-c)$ implies
\[
  |\det(M|_J)|\,|K_C|\le\#C\,|K_C|.
\]
On the other hand \eqref{capacity} for the entire real row gives
\[
  |\det(M|_J)|\le\#C
        \le\#\big(D_i\cap(c+J)\big)\le|\det(M|_J)|.
\]
Every occupied real row is consequently one lattice class of the
required size. Dividing $b$ by that size gives the determinant of
the quotient in absolute value, including the case $J=\R^d$.
This proves Proposition~\ref{real-layer}.
\qed

\section{Variable durations and returns to a vertex}\label{durations}

\subsection{Finite alphabets with relatively prime durations}\label{finite}
Suppose $B$ is nonresonant, the alphabet in \eqref{bounded} is finite,
$\gcd_i k_i=1$, and distinct addresses are uniformly separated within
words. We first construct a splitting \eqref{split} with a full
lattice in $J$ containing the row differences and stable under $B$.
We also prove that the characteristic polynomial of $B$ is integral.
The latter assertion will be needed before we can use a countable
return alphabet.

Choose $L$ divisible by all $k_i$, large enough that $r_i=L/k_i\ge d+1$.
Use only the repeated words $w_i=i^{r_i}$ at the common expansion
$M=B^L$. Every concatenation is an original word, so separation
holds, and $M$ is still nonresonant. Proposition~\ref{real-layer}
gives a nonzero $J$ and a lattice $\Lambda_*$ in it. Because
$\R[B^L]=\R[B]$ by \eqref{algebra}, we have $BJ=J$. Write
$C=B|_J$ and $F$ for the induced quotient map.

\subsubsection*{Recovering the counts}
Consider a sum of finite lists in a real vector space, retaining
multiplicities, and suppose every occupied sum has the same
multiplicity. The subgroup generated by the entries is finitely
generated and torsion-free, hence free abelian. In a basis represent
the lists by Laurent polynomials with positive integer coefficients
on their supports. The coefficient of an exponent in the product is
its multiplicity. Divide each factor by the greatest common divisor
of its coefficients. The product of the primitive factors is primitive,
since modulo any prime each factor is nonzero in a Laurent polynomial
domain. All nonzero coefficients of the product are still equal and
therefore equal one. By positivity, every coefficient on each
primitive support is one and every representation by support elements
is unique. Thus each original list has constant multiplicity and the
supports add directly.

Apply this to the projected list of $w_i$. Its multiplicity is
$|\det C|^L$ on its support by the proposition. Its $r_i$ factors
are the projections of $D_i$ transformed by $F^{jk_i}$,
$0\le j<r_i$, and have equal support size since $F$ is invertible.
If $Y_i$ is the support for the original letter and $m_i$ its common
multiplicity, directness gives
\[
      (\#Y_i)^{r_i}=|\det F|^L,\qquad m_i^{r_i}=|\det C|^L .
\]
Taking roots gives both counts in \eqref{split} at duration $k_i$.

\subsubsection*{Recovering a lattice at unit time}
Put $\mathcal D_i=(D_i-D_i)\cap J$ and $l=\dim J$.
Vary the $j$th copy of $D_i$ in $w_i$ within one row and hold the
other copies fixed. The resulting difference is in the same blocked
row, whence
\begin{equation}\label{copies}
                B^{jk_i}\mathcal D_i\subset\Lambda_*
                           \qquad(0\le j<r_i).
\end{equation}
For any one occupied row let $W$ be the real span of its differences
and their forward iterates under $B^{k_i}$. By Cayley--Hamilton
on $J$ the iterates $0,\ldots,l-1$ suffice. The row lies in a
translate of $W$. If $W\subsetneq J$, expansion on $J/W$ under
$B^{k_i}$ would give
\[
       |\det(B^{k_i}|_W)|<|\det C|^{k_i}=m_i,
\]
contrary to \eqref{capacity} for the original letter. Hence these
first $l$ iterates span $J$.

A real basis extracted from them is a rational basis of
$\spanop_\Q\Lambda_*$, as its coordinates in a lattice basis form a
nonsingular integer matrix. The extra iterate $j=l$ in \eqref{copies}
puts the image of that basis under $B^{k_i}$ in the same rational
space. Invertibility and finite dimension give equality of the rational
spaces, so negative powers also preserve it. B\'ezout's identity for
the $k_i$ implies that $B|_J$ preserves this rational space.
Its characteristic polynomial has rational coefficients. Its
eigenvalues are algebraic integers, since their $L$th powers are
eigenvalues of the integer matrix of $B^L|_J$ on $\Lambda_*$. One
can substitute $X^L$ into its monic characteristic polynomial.
The coefficients for $B|_J$ are thus rational algebraic integers,
hence integers.

Cayley--Hamilton now gives the $B$-stable lattice
\[
                       \Lambda=\sum_{j=0}^{l-1} B^j\Lambda_* .
\]
It contains $\Lambda_*$ and all row differences. It is discrete
because clearing the denominators of finitely many rational matrices
puts the sum inside one rational subdivision of $\Lambda_*$.

\subsubsection*{Passing to the quotient}
Each sequence of projected choices in a word $w$ accounts for
$|\det C|^{t(w)}$ distinct full addresses, by separation. A collision
between two projected sequences would violate \eqref{capacity} for
$J$. Above a fixed projected sequence the row lists, after subtracting
base points, have injective address maps. Indeed restoring the same
base points and quotient choices adds exactly the same offsets,
including the shear, to the two sums.

The quotient body is the projection of the full compact body.
It has positive volume by Fubini, since the full body has positive
volume and its sections are uniformly bounded. Now the quotient is critical, so Lemma~\ref{minimum} gives uniform
separation in the quotient. Nonresonance is inherited
because the quotient eigenvalues are among those of $B$.
Inducting in the quotient gives integrality of the characteristic
polynomial of $F$. The base in dimension zero has polynomial $1$.
Multiplication of the two diagonal characteristic polynomials proves
the assertion for $B$.

\subsection{Countably many lists}\label{countable}
Keep nonresonance, $\gcd_i k_i=1$, \eqref{bounded} and uniform
separation. Allow a countable alphabet and assume
\begin{equation}\label{orbit}
 \Gamma=\big\langle B^ju:u\in D_i,\ j\ge0,\ i\in I\big\rangle_\Z
                   \quad\text{is finitely generated}.
\end{equation}
We prove by induction on dimension that one periodic complement in
a full lattice works for almost every i.i.d.\ history.

In positive dimension take a finite subset of letters with duration
gcd one, possible by stabilization of the successive gcds. Exhaust
the alphabet by increasing finite subsets containing these letters.
The possible first subspaces $J$ furnished by Section~\ref{finite}
are finite in number. In fact for a fixed initial letter $i_0$ each
$J$ is spanned by the iterates $0,\ldots,d-1$ under $B^{k_{i_0}}$
of a subset of the finite set $D_{i_0}-D_{i_0}$. Choose one $J$
that occurs for arbitrarily large indices in the exhaustion.
The counts for this $J$ hold for every letter.

The group generated by all forward $B$-iterates of all differences
in $(D_i-D_i)\cap J$ is a subgroup of $\Gamma$, hence finitely
generated. Each of a finite set of generators is expressed using
only finitely many letters. Take one finite subset in the exhaustion
with this same $J$ and containing all these letters. Its stable
lattice contains every generator, hence all row differences for the
entire alphabet. This provides a single full lattice $\Lambda$ in $J$.

Identify $\Lambda$ with $\Z^{\dim J}$. In these coordinates $B|_J$
is integral. The row-difference lists satisfy \eqref{bounded} and
their address maps are injective by the restoration of the common
offsets above. Apply Lemma~\ref{equal} and Theorem~\ref{equalintegral}
to get one integral periodic row complement under the paired law.
The quotient satisfies \eqref{orbit} by taking the image, and has
\eqref{bounded} and uniform separation by the projection and volume
arguments above. Apply induction there, using the trivial complement
in dimension zero. Lemma~\ref{sections} gives a common complement in
the product lattice, with a common multiple of the two periods.

\subsection{First returns and the main theorems}
\begin{proof}[Proof of Theorems~\ref{paths} and~\ref{real}]
The edge data are finite. Hausdorff continuity, upper semicontinuity
and $|K_\omega|\le |K_{\sigma\omega}|$ hold as in Lemma~\ref{minimum}.
Stationarity gives equality almost surely. For clarity, let $m_i$
be the expected volume conditional on starting at $i$. Every vertex
has positive stationary mass. The Markov property gives
$m_i=\sum_{e:i\to j}p(e\mid i)m_j$. Following a maximum and its
successors shows that all $m_i$ coincide by strong connectivity.
Since shifted volumes agree almost surely, conditioning the volume
on any initial finite path gives the same constant $m$ at its terminal
vertex. Martingale convergence gives $|K_\omega|=m$ almost surely,
even for a periodic chain. Our hypothesis implies $m>0$. Every
allowed cylinder has positive probability, so upper semicontinuity
makes $m$ the minimum on all paths, and also at each start.

For each terminal vertex choose one positive-volume tail for which
all admissible incoming prefixes give disjoint cylinders in measure.
This is possible because each prefix has positive probability and
the conditional future law depends only on the terminal vertex.
Intersect the countably many full-measure events at that vertex.
Translation continuity for each chosen tail and the minimum of the
finitely many resulting positive separation constants give uniform
separation for the addressed sums $D_{\rev(w)}$ of every admissible
outer word $w$.

Fix a starting vertex $o$. Let $g$ be the gcd of the durations of
positive closed walks at $o$. Choose $h\ge1$ divisible by the orders
of all root-of-unity ratios of eigenvalues of $A^g$. Set $q=gh$ and
$B=A^q$. If a ratio of eigenvalues of $B$ is a root of unity then
the corresponding ratio for $A^g$ is a root of unity, so the two
eigenvalues of $B$ coincide. Thus $B$ is nonresonant.

Augment each vertex by elapsed time modulo $q$, starting at $(o,0)$.
Every reachable state can return to $(o,0)$. Close the path reaching
it by a connector to $o$, then repeat the resulting closed walk
enough times that the total duration is divisible by $q$. The
reachable chain is finite and irreducible. First returns occur almost
surely and successive return words form an i.i.d.\ sequence by the
strong Markov property. Every possible first-return word has positive
probability.

Their normalized durations $k_w=t(w)/q$ have gcd one. Indeed a finite
selection of closed walks already has duration gcd $g$. After dividing
these durations by $g$, their nonnegative sums attain every sufficiently
large integer. To see this, reduce modulo one generator. In the resulting
finite cyclic group the semigroup is a subgroup and is the whole group
by the gcd condition. Choose one nonnegative sum for each residue,
then add copies of the chosen generator. Concatenation thus realizes
every sufficiently large multiple of $q$ at $o$. Cutting each such
walk at all visits to $(o,0)$ expresses its normalized duration as a
sum of first-return durations. This proves the gcd assertion.

Give a return word $w=e_1\ldots e_s$ the list
$\widetilde D_w=D_{\rev(w)}$ computed with $A$. Its length is
$|\det B|^{k_w}$. For return words $w_1,\ldots,w_n$ in
increasing powers of $B$, the concatenated list is the original list
of $\rev(w_n\cdots w_1)$ in increasing powers of $A$.
The outer concatenation $w_n\cdots w_1$ is admissible at $o$.
This gives separation, and
\[
 B^{-k_w}\widetilde D_w
       =\sum_{j=1}^s A^{-t_{j-1}}\big(A^{-k_{e_j}}D_{e_j}\big)
\]
has a uniform norm bound by the finite edge data and summable inverse
powers of $A$. Thus \eqref{bounded} holds.

Apply Section~\ref{finite} first to a finite collection of return
words of normalized duration gcd one. This proves that $B$ has
integral characteristic polynomial without assuming \eqref{orbit}.
For an edge digit $u$, write $A^nu=A^r B^ju$ with $0\le r<q$.
By Cayley--Hamilton all these vectors lie in the integer span of
the finitely many such vectors with $j<d$. The return orbit group
is a subgroup of that finitely generated abelian group, proving
\eqref{orbit}. Section~\ref{countable} now supplies one periodic
complement $T_o$ in a full lattice. For integral input the return
data are integral in the original coordinates, so Lemma~\ref{equal}
and Theorem~\ref{equalintegral} give $T_o\subset\Z^d$ directly.

Expanding the return blocks recovers the original body by
\eqref{reverse}. Almost every path from $o$ has infinitely many
returns. Every minimum-volume path from $o$, including one that never
returns, is a limit of such typical tiled paths by positivity of
its prefix probabilities. The $L^1$ argument in Lemma~\ref{minimum}
passes the identity to that path. This proves Theorem~\ref{paths},
and taking one vertex and one loop of duration one proves
Theorem~\ref{real}.
\end{proof}

\begin{corollary}[A graph with a visible base]\label{base}
Let $A,k_e,D_e$ be as in Theorem~\ref{paths} on a finite strongly
connected directed graph. In particular $A\in\GL_d(\R)$ is expanding,
$k_e$ are positive integers and $\#D_e=|\det A|^{k_e}$. In a fixed
Euclidean space $\R^l$ suppose compact sets $Y_i$ of positive volume
satisfy $Y_i=\bigcup_{e:i\to j}g_e(Y_j)$ disjointly in measure for
invertible affine contractions $g_e$. Use the maps
\[
          (x,y)\longmapsto \big(A^{-k_e}(x+u),g_e(y)\big),
                   \qquad e:i\to j,\quad u\in D_e .
\]
If the full attractor at $i$ has positive volume and $Y_i$ admits a
fully periodic level-one tiling, then the full attractor at $i$
also admits a fully periodic level-one tiling.
\end{corollary}

\begin{proof}
Disjointness at each depth gives a unique path for almost every
$y\in Y_i$. Its horizontal section is precisely $K_\omega$, since
each digit choice on that path is allowed. Under normalized base
volume the edge probabilities are
\[
                   p(e\mid i)=|\det Dg_e|\,|Y_j|/|Y_i|.
\]
They are positive and sum to one by the disjoint decomposition.
The inverse map on the chosen piece returns normalized volume on
$Y_j$ by the affine change of variables, proving the Markov property.
By Fubini the section volume is positive with positive probability at
$i$. Since the stationary law gives $i$ positive mass, Theorem~\ref{paths}
applies and supplies a common complement for almost every such section
at this start. Outside the countably many translates of the exceptional
base set, the given base complement selects one good section almost
everywhere. Fubini gives the product tiling and the product of the two
period lattices gives full periodicity.
\end{proof}

\section{Examples and the role of the hypotheses}\label{examples}

\begin{example}[An expansion similar to no rational matrix]\label{quad}
Let
\[
 \begin{gathered}
 C=\begin{pmatrix}0&-7\\1&6\end{pmatrix},\qquad
 \alpha=3+\sqrt2,\quad\beta=3-\sqrt2,\qquad
 P_+=\frac{C-\beta I}{\alpha-\beta},\\
 A=\begin{pmatrix}C&P_+\\0&C\end{pmatrix},\qquad
 E=\{0,\ldots,6\}e_1,\qquad D=E\times E .
 \end{gathered}
\]
The roots of $X^2-6X+7$ both exceed one, and
$\det A=49=\#D$. The projector $P_+$ has entry $1/(2\sqrt2)$ at
$(2,1)$. On the $\alpha$-eigenline of $C$ it is the identity,
whereas on the $\beta$-eigenline it vanishes. Grouping the two
copies of each eigenline gives one Jordan block of size two at
$\alpha$ and two blocks of size one at $\beta$. For a rational
matrix the ranks at conjugate roots agree by conjugating every
minor of the matrix minus the root times the identity. The nullities
$1$ and $2$ here thus exclude similarity even to a rational matrix.
In particular no full lattice $H$ can have $AH\subset H$, since a
basis of $H$ would give an integer matrix.

We show directly that $K(A,D)$ is a fundamental domain of $\Z^4$.
First consider $U=K(C,E)$. Since $C\Z^2=7\Z\times\Z$, $E$
represents every class once. Successive reduction modulo $C\Z^2$
and division by $C$ show that
$E[n]=\sum_{j=0}^{n-1}C^j E$ represents every class modulo
$C^n\Z^2$ exactly once. Thus addresses are injective and $U$ has
positive area. Since zero is a digit, the projection of $U$ onto
$\R^2/\Z^2$ contains the grids $C^{-n}\Z^2/\Z^2$, represented by
$C^{-n}E[n]$. Their mesh tends to zero since $\|C^{-n}\|\to0$.
The compact image therefore covers the torus.

For $v=(x,y)\in(U-U)\cap\Z^2$, apply the two left eigenforms
$(1,\alpha)$ and $(1,\beta)$ to the digit differences and sum the
geometric series. This gives
\begin{equation}\label{bounds}
 \begin{aligned}
 |x+\alpha y|&\le 6/(\alpha-1)=6-3\sqrt2<2,\\
 |x+\beta y|&\le 6/(\beta-1)=6+3\sqrt2 .
 \end{aligned}
\end{equation}
Subtracting the forms yields $2\sqrt2|y|\le12$, so $|y|\le4$ and
$|x|<2+4(9/2)=20$. Negate $v$ if necessary to make $y\ge0$.
For every such candidate the following table gives signed digits
for $v=\sum_{j=0}^3 C^j\delta_j e_1$.
\[
 \begin{array}{c|c}
 y&(\delta_0,\delta_1,\delta_2,\delta_3)\\ \hline
 0,1 &(x,y,0,0)\\
 2 &(x+7,-4,1,0)\\
 3,4 &(x+14,y-5,-4,1)
 \end{array}
\]
Indeed $Ce_1=(0,1)$, $C^2e_1=(-7,6)$ and $C^3e_1=(-42,29)$.
Using $4<\alpha<9/2$ and $|x+\alpha y|<2$ puts each displayed
digit in $[-6,6]$. The positive and negative parts give two words
in $E[4]$, distinct when $v\ne0$. Criticality makes the translates
in $C^4U=U+E[4]$ disjoint in measure. Thus $U$ and $U+v$ have
null intersection for every nonzero integer $v$, which together
with torus coverage proves the fundamental-domain assertion.

As $P_+$ commutes with $C$, the upper-right block of $A^{-j}$
is $-j C^{-j-1}P_+$, by taking the power of the triangular matrix
after factoring out its diagonal. For almost every $z\in U$ its
unique lower address $(y_j)$ gives the upper section
\[
                      U-\sum_{j\ge1} j C^{-j-1}P_+y_j .
\]
The lower integer translates select one such section almost everywhere,
and the upper integer translates tile it by \eqref{translate}.
Fubini gives volume one and a tiling by $\Z^4$, proving the
counterexample to Conjecture~0.1. Equivalently, reduction onto the
unit cell identifies its $L^2$ space with that of the cell and
transports the ordinary integer Fourier basis.
\end{example}

\subsection{Two durations and irrational shear}\label{two}
Consider
\[
 A=\begin{pmatrix}4&\sqrt2\\0&2\end{pmatrix},\qquad
 X_s=\{0,1\}+\{0,8s\},\qquad X_s[k]=\sum_{j=0}^{k-1}4^jX_s .
\]
Use durations $k=2,3$ and lists
\[
 D_k=\{(\sqrt2\,y+x,y):0\le y<2^k,\ y\in\Z,\
                   x\in X_{1+2(y\bmod2)}[k]\}.
\]
For fixed signs $s_j\in\{1,3\}$ the low-power row sum of $n$
places has the form
\[
 a_0+\sum_{j=1}^{n-1}4^j(a_j+2s_{j-1}b_{j-1})
                  +4^n(2s_{n-1}b_{n-1}),\qquad a_j,b_j\in\{0,1\}.
\]
First read $a_0$ modulo four. Each middle place has a complete
residue list modulo four, so read and subtract that digit and
divide by four successively. The last bit is then determined.
This proves injectivity and $\#D_k=8^k$. For the full lists different
quotient words have distinct integer sums by binary expansion. For
the same quotient choices the shear cancels, leaving separated
integer row sums. Yet the group generated by forward iterates of
digit differences is nondiscrete. It contains $e_1$, $(\sqrt2,1)$
and $A(\sqrt2,1)-2(\sqrt2,1)=(3\sqrt2,0)$.

The quotient body is $[0,1]$. In the joint law of Lemma~\ref{sections}
the signs are independent fair choices given the durations. Write
$s_j$ for the sequence in outer order with each sign repeated for
the duration of its block. Moving the delayed bits one place gives
the row body, up to translation, as
\[
 \{0,2s_1\}+\sum_{j\ge1}4^{-j}W_{s_{j+1}},\qquad
                   W_s=\{0,1\}+\{0,2s\}.
\]
First use the unshifted signs $s_j$ in the series. Every resulting
body covers the circle modulo $\Z$ by complete residues at block
endpoints and the zero continuation. Its typical length is constant
by Lemma~\ref{minimum} applied to the independent blocks. Arbitrarily
many initial standard blocks $W_1$ have positive probability, giving
containment in $[0,1+O(4^{-n})]$ when their total duration is $n$.
Thus the typical length is exactly one and the typical body tiles
by $\Z$.

After deletion of the first place there remains a finite prefix
of complete residue lists followed by a typical independent block
tail. If $V$ tiles by $\Z$ and $W$ is complete modulo four, then
$(V+W)/4$ tiles by $\Z$, by decomposing $\Z=W\oplus4\Z$ before
rescaling. Thus the shifted series also tiles by $\Z$ almost surely.
Since $2s_1\equiv2\bmod4$, the two shifts together with $\{0,1\}$
give complete residues modulo four. Formula~\eqref{slice} therefore
gives the common complement $(\{0,1\}+4\Z)\times\Z$.

\subsection{External paths and unions of outgoing images}
\begin{example}[Exceptional paths and graph-directed obstructions]\label{graphs}
For a finite nonempty $P\subset\Z$ put $K_P=P+[0,1]$. Any real
translation tiling by $K_P$ gives an integer tiling by $P$. Indeed,
interval packing makes the centers locally finite, hence countable.
Choose $u\in(0,1)$ such that all $u+n$, $n\in\Z$, avoid all translated
endpoints and all null exceptions to the tiling equation. A center
$t$ contributes exactly the sites $P+\lceil t-u\rceil$, without
repetition of the sampled shifts. If two bodies share a complement,
use the same $u$ for both. In any resulting integer tiling by $P$,
counting sites in a long interval shows the center density is
$1/\#P$, since only a bounded number of boundary sites can affect
the count.

\smallskip
\noindent\emph{An exceptional path.}
At radix three use $\{0,1,5\}$ and $\{0,2,4\}$. Both represent all
residues modulo three, so every word is injective and the minimum
volume is positive. The second constant path gives $[0,2]$.
Using the first list once and then the second forever gives, after
multiplication by three, $[0,3]\cup[5,7]=K_P$ with
$P=\{0,1,2,5,6\}$. Its positive differences are $1,\ldots,6$.
Sampled centers would have spacing at least seven but density
$1/5>1/7$. Thus this path body cannot tile at level one. Its volume
$5/3$ exceeds the minimum, since the latter is an integer by
\eqref{corr} and the pattern argument in Section~\ref{integral}.

\smallskip
\noindent\emph{The starting vertex matters.}
Take the two bodies $K_0=[0,2]$ and $K_1=[0,1]+\{0,2\}$. Then
\[
                2K_0=K_1+\{0,1\},\qquad
                2K_1=K_0+\{0,4\}.
\]
Use these as cross edges of duration one and add at each vertex
a loop of duration two given by composing the two cross edges.
Their lists are respectively $\{0,2,4,6\}$ and $\{0,1,8,9\}$.
The resulting graph has a positive transition matrix when every
edge has positive probability. Every path from $i$ gives $K_i$,
by iterating the selected identities and letting the remaining
diameters shrink to zero. The bodies tile separately by $2\Z$ and
$\{0,1\}+4\Z$. A common complement would, by simultaneous sampling,
give a binary function satisfying
\[
              a(n)+a(n-1)=a(n)+a(n-2)=1\qquad(n\in\Z).
\]
The first equation gives period two, and the second then gives
$2a(n)=1$, which is impossible.

\smallskip
\noindent\emph{An ordinary graph with neither vertex tileable.}
For $P=\{0,1,3\}$ and $Q=\{0,2,3\}$ one has
$P\sqcup(2+Q)=\{0,\ldots,5\}$. Thus for $W=P,Q$,
\begin{equation}\label{graphunion}
 6K_W=\bigcup_{a\in W}\big((6a+K_P)\cup(6a+2+K_Q)\big).
\end{equation}
The partition gives six unit cells in each block, with disjoint
interiors. After division by six the maps are contractions, so these
are the vertex attractors. Each vertex has volume three and six
distinct outgoing shifts. The count matrix has both rows $(3,3)$
and is primitive. Both shapes have positive differences $1,2,3$,
forcing sampled spacing at least four against density $1/3$.

\smallskip
\noindent\emph{Separate tilings in an ordinary graph.}
Use $P=\{0,1\}$ and $Q=\{0,2\}$. Now
$P\sqcup(2+Q)\sqcup(3+Q)=\{0,\ldots,5\}$. Add $6a+3+K_Q$
to the union in parentheses in \eqref{graphunion}. Both rows
of the count matrix are $(2,4)$. The attractors are exactly the
two separately tileable shapes above with incompatible complements.

In these ordinary unions an edge specifies one map. If every edge
instead had a full critical list and all images indexed by $(e,u)$
formed a disjoint union in measure, positive vertex volumes $v_i$
would satisfy $v_i=\sum_{e:i\to j}v_j$. A vertex of smallest volume
would have a single outgoing edge to a vertex of the same volume.
Following successors and using strong connectivity rules out branching.

\smallskip
\noindent\emph{Criticality in Corollary~\ref{base}.}
Use one vertex with two unit-duration loops, base $[0,1]$ and maps
$y\mapsto(y+i)/2$, $i=0,1$. Put $A=5$, $P=\{0,1,3\}$ and use
$D=5P+\{0,1\}$ on both edges. Since
$P+\{0,1\}=\{0,\ldots,4\}$, we have $5K_P=K_P+D$ as sets.
The full attractor is $K_P\times[0,1]$. A tiling of this product
would give one of $K_P$ by slicing at a generic height, by Fubini
and avoidance of the countably many boundary heights. This contradicts
the spacing obstruction. Here $\#D=6\ne5$.
\end{example}

\begin{proposition}\label{embed}
For every nonempty finite $F\subset\Z^d$, a translate of
$F+[0,1]^d$ occurs as a vertex attractor of a primitive integral
graph-directed system with a common scalar expansion $N>1$,
equal vertex volumes $m=\#F$, and $N^d$ distinct outgoing shifts
per vertex. Each other vertex body can be chosen to be a translate
of the same shape or a lattice tile.
\end{proposition}

\begin{proof}
Choose a positive integer $l\equiv1\pmod m$ larger than the
first-coordinate diameter of $F$. After one common integral
translation the $m$ disjoint copies $F+jle_1$, $0\le j<m$, fit
in $\{0,\ldots,N-1\}^d$ for a sufficiently large multiple $N>1$
of $m$. For each element of $F$ the copies use one site in every
first-coordinate residue modulo $m$. Thus they use $m$ sites per
residue, leaving equal counts. Partition the remaining sites into
sets taking one from each residue. Each such set tiles $\Z^d$
by $m\Z\times\Z^{d-1}$.

Denote all parts by $P_i$, choose $r_i\in P_i$ and put
$K_i=P_i-r_i+[0,1]^d$. Then
\[
      NK_i=\bigcup_{a\in P_i}\ \bigcup_j
                         \big(N(a-r_i)+r_j+K_j\big).
\]
For fixed $a$ the pieces fill one cube of side $N$ disjointly in
measure. These cubes have disjoint interiors as $a$ varies. Reducing
a shift modulo $N$ recovers $r_j$, thus $j$, and the shift then gives
$a$. There are $N^d/m$ vertices and each count entry is $m$, giving
a positive matrix and $N^d$ distinct shifts from each vertex. After
division by $N$ these maps are contractions, which proves that the
displayed compact bodies are the attractors.
\end{proof}

\section*{Code availability}
The accompanying script \texttt{verify\_certificates.py} checks the
exact finite certificates corresponding directly to the examples and
auxiliary identities in this paper: the quadratic projector and signed
digit expansions in Example~\ref{quad} (\texttt{PROJECTOR4},
\texttt{LATTICE4}), the two-duration complement in Section~\ref{two}
(\texttt{CLOCK2}), the return-word gcd, spacing obstructions and
non-criticality obstruction in Example~\ref{graphs} (\texttt{RETURN},
\texttt{GRAPH}, \texttt{EXCEPTION}, \texttt{CRITICAL}), the 48-vertex
embedding in Proposition~\ref{embed} (\texttt{EMBED}), the merging
components example in Remark~\ref{merge} (\texttt{MERGE}), and
Tijdeman prime-dilation identities (\texttt{MODP}). All computations
use exact arithmetic. The volume and ergodic arguments, measurability
of exceptional sections, limiting measures, Fourier and Haar arguments,
lattice descent and induction are proved in the text.

\section*{AI Declaration}
Generative language models assisted in developing and checking the
mathematical arguments, editing this manuscript and preparing the
finite verification code. The author takes full responsibility for
the statements, proofs, references and code.

\end{document}